\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=6.18in,height=8.92in,headheight=14pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,enumitem}
\usepackage{microtype,fancyhdr,xcolor}
\definecolor{ink}{HTML}{173F5B}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdfauthor={Saman Farhat},pdftitle={Rainbow basis decompositions and prescribed columns in matroids of large girth}]{hyperref}
\usepackage{bookmark}
\setlist{leftmargin=*,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\D}{\Delta}
\newcommand{\name}[1]{\smallskip\noindent\textbf{#1.}\enspace}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\outcome}{\max\{0,(q-3)(k-1)+1\}}
\newcommand{\sm}{\setminus}
\newcommand{\br}[1]{\{1,\ldots,#1\}}
\newcommand{\Nq}{N(q)}
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Rainbow bases and prescribed columns}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\sfManuscriptTitle{Rainbow basis decompositions and prescribed columns in matroids of large girth}{Saman Farhat}
\begin{abstract}
Let $n$ disjoint bases of a rank-$n$ matroid form the rows of a square.
Suppose every $n-q$ elements of their union are independent (girth at
least $n-q+1$). We can permute each row to make every column a basis
if $n\ge(q+1)(2q-1)$ for integers $q\ge3$ or $n\ge11$ for $q=2$.
The construction runs in polynomial time using rank queries and
allows overlaps under a stronger rank bound.

Now prescribe disjoint basis columns, each using every row once.
Suppose the free entries partition into $k\ge4$ bases when rows are
ignored. Girth at least $n-1$ on these entries guarantees completion
for $n\ge11$. At girth at least $n-2$ and $n\ge20$, the minimum
total shortfall in column ranks is at most one. This is sharp for
every $4\le k\le n-2$. For $k=n-1$ and independent free rows the
shortfall is zero.

Under the general rank and girth bounds on the free entries, measuring
rank relative to a suitable set gives a matroid of rank $d\le q$.
The minimum shortfall
is $kd-b$, where $b$ is the maximum number of labels covered there
by $k$ disjoint independent sets, each using distinct rows.
For fixed $k\ge4$ and bounded $q$ we compute this minimum in polynomial
time. With $q$ unbounded, completion is NP-hard for every fixed $k\ge2$.

In any matroid whose labels partition into $k\ge2$ independent sets,
we can choose such a partition with no row repeated in any set if
each row has size at most $k$ and the number of labels exceeds the
rank by at most $3k-4$. This can fail at $3k-3$.
\end{abstract}

\section{Introduction}

How much freedom do we have in choosing the first two columns of a
square whose rows and columns must all be bases? We ask this question
for a matroid, which specifies which subsets of a finite set are
independent. Its maximal independent sets are its \emph{bases}, and
their common size is its \emph{rank}.

Put one basis in each row. Choose two disjoint bases for the first two
columns, each taking one entry from every row. Before going further,
forget the rows and try to partition the remaining entries into bases.
If this fails, we cannot complete the square. When does success in
this test guarantee that we can finish without changing either column?

Take $20$ disjoint row bases in rank $20$ and suppose every $17$
entries are independent. With all columns free we can always permute
the entries within rows to make every column a basis. Yet two prescribed
columns can prevent completion even when the remaining $360$ entries
partition into $18$ bases. In our example, releasing either column
suffices. If every $18$ entries are independent, the test guarantees
completion even with as many as $16$ prescribed columns.

Rota's basis conjecture asks whether every square of row bases
admits a solution when all columns are free. Huang and
Rota~\cite[Conjecture~4 and following remark]{HR} give the vector
space formulation over an infinite field and mention the matroid
analogue. Wild~\cite[Sect.~1]{Wild} allows repeated bases. In the
unrestricted square the rows themselves give a partition into bases.
Prescribing columns removes that particular partition.

\subsection{Full decompositions}

In a matroid $M$ the empty set is independent, subsets of independent
sets are independent, and the following \emph{augmentation} rule holds.
Given two independent sets of different sizes, one can enlarge the
smaller by an element of the larger while preserving independence.
It follows that all maximal independent subsets of a set $X$ have the
same size. We call them bases of $X$ and write $r_M(X)$, or simply
$r(X)$, for their size. The \emph{restriction} $M|X$ keeps exactly the
independent sets contained in $X$.

A \emph{circuit} is a minimal dependent set. The \emph{girth} $g(M)$
is the smallest circuit size, or infinity if every set is independent.
Thus $g(M)\ge n-q+1$ means that every set of at most $n-q$ elements
is independent. A one-element circuit is a \emph{loop}, and two
elements forming a circuit are \emph{parallel}. A matroid with no
loops or parallel pairs is \emph{simple}.

Give each entry its own label, representing repeated occurrences of
an element by parallel copies. We always restrict to the entries in
question. A set is \emph{rainbow} if it takes at most one label from
each row. An \emph{ordinary} partition imposes no row condition. With
$n$ rows and rank $n$, a rainbow basis uses every row exactly once.
Thus permuting the entries within rows to make all columns bases
is equivalent to partitioning the labels into rainbow bases.

For an integer $q\ge2$ put
\[
 N(q)=
 \begin{cases}
 11& q=2,\\
 (q+1)(2q-1)&q\ge3.
 \end{cases}
\]

\begin{theorem}[The square]\label{th:square}
Let $R_1,\ldots,R_n$ be disjoint bases of a rank-$n$ matroid $M$ on their
union. If $g(M)\ge n-q+1$ and $n\ge N(q)$, then the labels can be
partitioned into $n$ rainbow bases.
\end{theorem}

The first four sufficient ranks, for $q=2,3,4,5$, are $11,20,35,54$.
For fixed $0<c<1/\sqrt{2}$ we may take $q=\lfloor c\sqrt n\rfloor$
once $n$ is sufficiently large, since then
$N(q)=2q^2+q-1\le 2c^2 n+c\sqrt n$.

To allow overlaps, group together occurrences of the same element
and of parallel elements. Each such \emph{parallel class} gives a
single \emph{symbol}. The matroid on these symbols is the
\emph{simplification} of the union. The rank of any set of labels is
the rank of its symbols. No row repeats a symbol. Let $\kappa$ be
the largest number of rows using one symbol. A \emph{rank oracle}
returns the rank of a specified subset.

\begin{theorem}[Overlapping bases]\label{th:overlap}
Let $R_1,\ldots,R_n$ be bases of a rank-$n$ matroid, possibly with repetitions.
If the simplification of their union has girth at least $n-q+1$ and
\[
            n\ge N(q)+\max\{8,q+3\}(\kappa-1),
\]
then the occurrences partition into $n$ rainbow bases. A rank oracle
suffices to find the partition in polynomial time under these promises.
\end{theorem}

Theorem~\ref{th:square} is the case $\kappa=1$, since its girth
hypothesis excludes parallel pairs. Both parameters may grow in
Theorem~\ref{th:overlap}. For $\alpha>0$, $\beta\ge0$ with
$2\alpha^2+\alpha\beta<1$, the bound holds for
$q=\lfloor\alpha\sqrt n\rfloor$ and $\kappa\le1+\beta\sqrt n$
in sufficiently large rank. Indeed the right side of the rank bound
is at most $(2\alpha^2+\alpha\beta)n+(\alpha+3\beta)\sqrt n$ once
$q\ge5$.

A matroid is \emph{paving} if its girth is at least its rank.
Geelen and Humphries~\cite[Theorem~1.1]{GH} proved the disjoint
square case for paving matroids. For $n\ge3$ they even allow a
different rank-$n$ paving matroid for each target column, provided
the corresponding input row is a basis in that matroid. At girth
at least $n-o(\sqrt n)$ with each element in $o(\sqrt n)$ rows,
Friedman and McGuinness~\cite[Theorem~1.3 of the preprint]{FM}
obtained $n-o(n)$ disjoint rainbow bases. In this range the girth
bound already excludes parallel pairs of distinct elements for large
$n$. Thus the multiplicity bound passes to symbols. We can take
$q=o(\sqrt n)$ with $q\ge2$, so both terms in the rank bound of
Theorem~\ref{th:overlap} are $o(n)$. We obtain all $n$ bases.
Without a girth or
multiplicity assumption, Montgomery and
Sauermann~\cite[Theorem~1.5]{MS} obtained $(1-o(1))n$ disjoint
rainbow bases.

\subsection{The free columns}

Delete the prescribed columns, retaining the row of each unused
label. If the remaining labels partition into bases, they still
have rank $n$. We therefore consider a \emph{free array} of $n$ rows
of $k$ labels each, $4\le k\le n$, with a rank-$n$ matroid $M$ on
these $nk$ labels. Each label occurs once. Here we test girth on the
remaining \emph{labelled restriction}, before simplification. We also
allow arrays given directly, even with dependent rows.

A \emph{layout} permutes each row separately. Write $C_1,\ldots,C_k$
for its columns. A column $C_j$ is \emph{deficient} if its rank is
less than $n$, and its deficit is $n-r_M(C_j)$. The minimum total
rank deficit is
\begin{equation}\label{eq:loss}
 \D=\min_{\text{layouts}}\sum_{j=1}^k\bigl(n-r_M(C_j)\bigr).
\end{equation}
Thus $\D=0$ means that we can complete the array. If $\D=1$, we can
make all but one column bases and the last has rank $n-1$.

\begin{theorem}[Prescribed columns]\label{th:boundary}
Suppose the free array admits an ordinary partition into $k$ bases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $n\ge11$ and $g(M)\ge n-1$, then $\D=0$.
\item If $n\ge20$ and $g(M)\ge n-2$, then $\D\le1$. If also $k=n-1$
and the free rows are independent, then $\D=0$. For every
$n\ge20$ and $4\le k\le n-2$ equality $\D=1$ occurs after prescribing $n-k$
rainbow bases in a solvable square of girth $n-2$. Releasing any one
of these bases permits completion.
\item If $n\ge N(q)$ and $g(M)\ge n-q+1$, then
\[
                       \D\le\outcome .
\]
\end{enumerate}
\end{theorem}

The sharpness in part~\textup{(ii)} concerns the amount of rank lost.
The rank and width bounds are sufficient conditions. In the opening
example $q=3$ and $k=18$. Releasing one column adds a basis to the
ordinary partition and leaves each row independent of size $19$.
The entire square has girth at least $18$, so the enlarged free
restriction keeps that bound. Thus the one-column assertion applies.
When more than two columns
are prescribed, the same reasoning no longer applies after releasing
one. Section~\ref{sec:lift} gives a single exchange that works for
any choice of the released column in our examples.

Chow~\cite[Conjecture~2 and Theorem~3]{Chow} showed that a proposed
three-column assertion with partially specified independent rows
would imply Rota's conjecture. Harvey, Kir\'aly and
Lau~\cite[Theorem~1.5]{HKL} gave counterexamples to the rectangular
assertion for widths from $2$ through $n/3$. Lin~\cite[Theorem~1.1
and Proposition~4.1]{Lin9} constructed examples using spanning trees
through width $n-2$, including a pair of rainbow trees that cannot
be extended. Our examples retain the obstruction at girth $n-2$ and
measure exactly how much rank it costs.

\subsection{How much dependence can the row condition tolerate?}

The \emph{closure} or \emph{span} $\cl X$ consists of the elements
whose addition to $X$ leaves its rank unchanged. A \emph{flat} equals
its closure. In a loopless matroid a \emph{point} is a flat of rank
one, a \emph{line} a flat of rank two. A point may contain several
parallel labels. The \emph{nullity} $\nu(X)=|X|-r(X)$ counts the
labels in excess of rank.

We will use \emph{rank submodularity},
\[
              r(X\cup Y)+r(X\cap Y)\le r(X)+r(Y).
\]
Indeed, extend a basis of $X\cap Y$ to a basis of $X$ and then to
one of $X\cup Y$. The last extension uses only labels of $Y$.
Together with the original basis of $X\cap Y$ these labels form an
independent subset of $Y$, giving the inequality.

A partition into $k$ independent sets uses at most $k$ labels on any
point and $2k$ on any line. For the general estimate in
Theorem~\ref{th:boundary} we need to know when these two counts suffice
even if every set must also be rainbow.

In a partition into $k$ independent sets we allow empty colour
classes. If there are at least $k$ labels, we can always make the
classes nonempty by splitting sets. This preserves both independence
and the rainbow condition.

\begin{theorem}[Sharp nullity threshold]\label{th:null}
Let a loopless matroid on $E$ have its labels partitioned into any number of
rows of size at most $k$, where $k\ge2$. If $\nu(E)\le3k-4$, then $E$
partitions into $k$ independent rainbow sets if and only if each point
has size at most $k$ and each line has size at most $2k$.
Even among matroids admitting an ordinary partition into $k$ independent
sets, the least nullity at which rainbow partition can fail is $3k-3$.
\end{theorem}

The rows may be dependent, as in the sharpness example based on
Lin's three groups on four vertices~\cite[Sect.~2]{Lin9}. In
Section~\ref{sec:null} we partition the labels into blocks so that
each rainbow circuit lies in a single block. This lets us bound
nullity separately in different blocks. Appendix~\ref{app:reserve}
uses this extension when the unused labels must themselves be
independent.

The row rule defines a second matroid, the \emph{partition matroid}
whose independent sets meet each row at most once. Partitioning into
sets independent in both matroids is called \emph{common colouring}.
Davies and McDiarmid~\cite{DM} showed that $k$ colours suffice
whenever they suffice separately for two matroids with the following
exchange property. For any two bases of either matroid one can pair
the elements outside their intersection so that exchanging any subset
of matched pairs preserves both bases. B\'erczi and
Schwarcz~\cite[Theorems~1 and~5]{BS} recall this result and allow
the two bases to be repartitioned before the pairing.
Lin~\cite[Theorem~1.1]{Lin3} proves
that if one matroid is paving and each admits a partition into $k$
independent sets, a common partition exists for $k\ge3$. We use the
forced exchanges in Lin's proof in ranks three and four. A row may
meet several blocks, so we must also show how to carry an exchange
through other blocks without spoiling independence there.

\subsection{Why a small rank controls the deficit}

A \emph{hyperplane} is a flat of rank one less than the ambient rank.
Under our girth and rank hypotheses we can increase the rank of a
deficient column by changing at most three rows, unless its span
already contains almost all entries. The change keeps each old column
span inside the new one at the same position.

Intersect the hyperplanes that miss few entries. The intersection is
a flat $F$ of rank at least $n-q$. Measuring the rank contributed by
a set beyond $F$ gives a matroid of rank at most $q$, the contraction
by $F$. In this matroid try to fill $k$ columns with disjoint
independent rainbow sets, allowing as many entries per column as the
rank permits. Theorem~\ref{th:exact} identifies the fewest vacancies
with $\D$, even without an ordinary partition. This gives an exact
algorithm for bounded $k,q$. Section~\ref{sec:algorithm} derives
hardness for growing rank in the contraction from the problem of
partitioning the edges of a graph into rainbow spanning
trees~\cite[Theorem~1]{HKK}.

The distinction between a square and a free array appears already in
this small matroid. In the square each row supplies a basis of the
contraction. In the free array a basis supplied by the ordinary
partition may use a row several times. We first establish the local
repair that makes this reduction possible.

\section{Repairing a deficient column}\label{sec:repair}

Suppose a column $D$ has rank less than $n$. We would like to replace
one of its redundant entries by an entry outside its span. The difficulty
is to compensate the column that supplies the new entry. We show that
either a change in at most three rows suffices or the span of $D$
already contains almost all the entries.

We use the same argument for two inputs.\nopagebreak
\begin{enumerate}[label=\textup{(\alph*)}]
\item In a free array of width $k\ge4$, assume $n\ge N(q)$ and
$g(M)\ge n-q+1$. The girth bound excludes parallel pairs, so every
label is a separate symbol and $\kappa=1$.
\item In the square of Theorem~\ref{th:overlap}, put $k=n$ and work
in the simplification of the union of the rows.
\end{enumerate}
In either case write $M$ for the matroid on the set $E$ of symbols,
$r$ for its rank function and $\cl$ for closure. We count occurrences
by writing $w(X)$ for the number of entries whose symbols belong to
$X\subseteq E$. Thus $w(E)=nk$ and $w(X)\le\kappa|X|$. Put $h=\kappa-1$. Allowing
$nh$ occurrences for the possible repetitions, we set
\begin{equation}\label{eq:L}
                    L=(k-1)(2q-1)+nh .
\end{equation}

A layout is \emph{proper} if no symbol occurs twice in a column.
Every layout in (a) is proper. A change \emph{preserves spans} if, at each
column position, the new column spans the old one. In particular the
span may increase. We take ranks and closures of columns on their sets
of symbols.

\begin{lemma}[Local repair]\label{lem:local}
Let $D$ be a deficient column in a proper layout. Either
$w(E\sm\cl D)\le L$, or a simultaneous change in at most three rows
keeps the layout proper, preserves spans and strictly increases $r(D)$.
Only the $k$ columns under consideration are used.
\end{lemma}

Call a row index \emph{active} in a column if removing the entry there
leaves the rank unchanged. The remaining entries then span the old
column. Every member of a circuit in the column is active. In a
proper deficient column a circuit occupies at least $n-q+1$ positions,
leaving at most $q-1$ inactive indices.

For a basis column $B=(b_i)_{i=1}^n$ we must specify the incoming
symbol before we can tell which positions are available. For $z\notin B$
put
\[
     S_B(z)=\{i:(B\sm\{b_i\})\cup\{z\}\text{ is a basis}\}.
\]
Adding $z$ to $B$ creates a unique circuit, called the \emph{fundamental
circuit} of $z$ with respect to $B$. Indeed every circuit in the
enlarged set uses $z$. Two distinct ones would have independent
intersection, so rank submodularity would give their union nullity
at least two. This is impossible since $B\cup\{z\}$ has nullity one
and adding labels cannot decrease nullity. Deleting $b_i$ from
$B\cup\{z\}$ gives a basis exactly when $b_i$ lies in this circuit.
Thus $S_B(z)$ has size at least $n-q$, or
\begin{equation}\label{eq:support}
     |\br n\sm S_B(z)|\le q.
\end{equation}
A failed replacement tells us which hyperplane contains $z$. This is
useful when we replace two entries at once.

\begin{lemma}\label{lem:two}
If $z,w\notin B$, $i\notin S_B(z)$, $j\in S_B(z)$ and $i\in S_B(w)$,
then $(B\sm\{b_i,b_j\})\cup\{z,w\}$ is a basis.
\end{lemma}
\begin{proof}
The set $(B\sm\{b_i,b_j\})\cup\{z\}$ is independent of size $n-1$
because $j\in S_B(z)$. It lies in the hyperplane
$\cl(B\sm\{b_i\})$ because $i\notin S_B(z)$. Hence it spans this
hyperplane. The condition $i\in S_B(w)$ puts $w$ outside it, as
required.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:local}]
Write $D=(x_i)$ and $K=\cl(D)$. For each other column $B=(b_i)$ form
the set of candidate rows
\[
 I_B=\{i:i\text{ is active in }D,\quad b_i\notin K,\quad x_i\notin B\}.
\]
At such a row $D\sm\{x_i\}$ still spans $K$ and $b_i$ lies outside
$K$. Swapping $x_i$ and $b_i$ therefore keeps both columns proper,
preserves the span of $D$ and increases its rank by one. We have
only to look after the span of $B$.

If $|I_B|\le q$ for every $B$, count the occurrences outside $K$.
Each of the $k-1$ other columns contributes at most $q$ candidates
and at most $q-1$ entries at inactive indices of $D$. The remaining
occurrences have $x_i\in B$. For fixed $i$ the occurrence in $D$
leaves at most $\kappa-1=h$ other occurrences of $x_i$. Thus at most
$h$ columns $B$ contribute such a failure at $i$, even when $x_i$
occurs in $B$ in a different row. Summing gives
$w(E\sm K)\le(k-1)(2q-1)+nh=L$.

We may therefore fix $B$ with $|I|\ge q+1$, where $I=I_B$. If $B$
is deficient, some $i\in I$ is active in $B$ and a swap at $i$ works.
If $B$ is a basis, a swap works whenever $i\in S_B(x_i)$ for some
$i\in I$. This leaves the case in which $B$ is a basis and
\begin{equation}\label{eq:firstfailure}
                 i\notin S_B(x_i)\qquad(i\in I).
\end{equation}
We will give $B$ a second new entry in a row $j$ chosen before $i$.

\medskip\noindent\textbf{Two auxiliary columns.}
Since $k\ge4$, we can choose distinct columns $C=(c_i)$ and $P=(p_i)$
other than $D,B$. Choose them to minimize
\[
                  |B\cap C|+|B\cap P|+|C\cap P|.
\]
For $h=0$ the sum is zero. For $h>0$ we have $k=n$, and the sum of the
intersection sizes of any one column with all the others is at most
$nh$. Choose $C,P$ uniformly without replacement from the $n-2$
available columns. Each intersection with $B$ has expectation at most
$nh/(n-2)$. Conditional on $C$, the expected size of $C\cap P$ is at
most $nh/(n-3)$. The minimum is therefore at most
\[
                 \frac{2nh}{n-2}+\frac{nh}{n-3}\le4h.
\]
The inequality holds for $n\ge12$, and here $n\ge19$ when $h>0$.

Let $U$ consist of the indices $j$ for which each of $b_j,c_j,p_j$
is absent from the other two columns among $B,C,P$. For each pair
of columns, each common symbol excludes at most two indices, one
in each column. Summing over the three pairs gives
\begin{equation}\label{eq:U}
                    |U|\ge u:=n-8h\ge\Nq .
\end{equation}

We want many choices of $i$ for each $j$, so let $J$ consist of the
$j\in U$ for which $j\in S_B(x_i)$ for more than $q$ indices $i\in I$.
Each $j\in U\sm J$ fails at least $|I|-q$ of these tests. By
\eqref{eq:support} each $i$ accounts for at most $q$ failures. Hence
\[
 |U\sm J|(|I|-q)\le q|I|,\qquad
 |J|\ge a:=u-q(q+1),
\]
where we used \eqref{eq:U} and $|I|/(|I|-q)\le q+1$. For the final count we record
\begin{equation}\label{eq:threshold}
              a\ge q,\qquad \frac{2q-2}{u}+\frac{2q}{a}<1.
\end{equation}
At $q=2$ we have $u\ge11$, $a\ge5$ and the sum is at most
$2/11+4/5=54/55$. For $q\ge3$, the bound $u\ge(q+1)(2q-1)$ gives
$a\ge q^2-1$. The two terms are at most $1/5$ and $3/4$, respectively,
by $(2q-3)(q-3)\ge0$ and $(3q+1)(q-3)\ge0$.

For any $j\in J$ and either choice $w=c_j$ or $w=p_j$, we can now
choose $i\in I$ with
\begin{equation}\label{eq:choose}
                j\in S_B(x_i),\qquad i\in S_B(w).
\end{equation}
Indeed $w\notin B$, so the second test excludes at most $q$ of the
more than $q$ candidates supplied by the first. By
\eqref{eq:firstfailure}, $i\ne j$. Also $w\ne x_i$, since their
replacement tests at $i$ have opposite outcomes. Lemma~\ref{lem:two}
now permits $B$ to replace $b_i,b_j$ by $x_i,w$.

If $C$ is deficient, some $j\in J$ is active in $C$ since $|J|\ge q$.
Take $w=c_j$ and choose $i$ by \eqref{eq:choose}. Swap $D,B$ in
row $i$ and $B,C$ in row $j$. The incoming $b_j$ is absent from $C$,
and $C$ gives up an active entry. The same two swaps work if $C$ is
a basis and $j\in S_C(b_j)$ for some $j\in J$. We may use $P$ in
place of $C$ in either argument. We are left with two bases satisfying
\begin{equation}\label{eq:auxfailure}
            j\notin S_C(b_j),\qquad j\notin S_P(b_j)
                        \qquad(j\in J).
\end{equation}

\medskip\noindent\textbf{Closing the exchange.}
To compensate $C$ for taking $b_j$, we bring in $p_t$ from a further
row $t$. We seek $(j,t)\in J\times U$ satisfying
\begin{align}
           t\in S_C(b_j),\qquad & j\in S_C(p_t), \label{eq:C}\\
 \text{and, if }t\notin S_P(c_t),\qquad
           t\in S_P(c_j),\qquad & j\in S_P(c_t). \label{eq:P}
\end{align}
Both indices belong to $U$. Thus $b_j,p_t$ are absent from $C$,
$c_j,c_t$ are absent from $P$, and all these tests are defined.
The first test forces $t\ne j$ by \eqref{eq:auxfailure}.
Lemma~\ref{lem:two}, now with failed index $j$, allows $C$ to give up
$c_j,c_t$ for $b_j,p_t$.

The entry that $B$ receives in row $j$ depends on whether $P$ can
accept $c_t$ at $t$. The table gives the simultaneous permutations.
A cycle sends each entry to the next named column and the last entry
to the first.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Condition & $w$ in \eqref{eq:choose} & Row $i$ & Row $j$ & Row $t$\\
\midrule
$t\in S_P(c_t)$     & $c_j$ & $(D\,B)$ & $(B\,C)$ & $(C\,P)$\\
$t\notin S_P(c_t)$ & $p_j$ & $(D\,B)$ & $(B\,C\,P)$ & $(C\,P)$\\
\bottomrule
\end{tabular}
\end{center}
In the first case $P$ makes just the replacement at $t$. In the second,
apply Lemma~\ref{lem:two} to $P$ with failed index $t$ and incoming
symbols $c_t,c_j$ in that order. The two tests in \eqref{eq:P} give
exactly the other two hypotheses. In either case choose $i$ by
\eqref{eq:choose} with the indicated $w$. All three columns $B,C,P$
remain bases, hence are proper and span $E$. The only change in $D$
is the replacement at $i$, which increases its rank and preserves its
old span. If $i=t$, the swaps in that row use disjoint pairs of
columns. Only the final columns need to pass the tests.

\medskip\noindent\textbf{Counting the excluded pairs.}
Put $T=\{t\in U:t\notin S_P(c_t)\}$ and $f=|T|$. In \eqref{eq:C}
fix $j$ for the first test and $t$ for the second. By
\eqref{eq:support} the tests exclude at most $q|J|+q|U|$ pairs in
all. On $J\times T$ the analogous count for \eqref{eq:P} gives
$q|J|+qf$, fixing $j$ for $t\in S_P(c_j)$ and $t$ for
$j\in S_P(c_t)$. For every $t\in J\cap T$ we have counted $(t,t)$ at
least three times. It fails the first test in \eqref{eq:C} by
\eqref{eq:auxfailure} and both tests in \eqref{eq:P} by definition
of $T$. Since $|J\cap T|\ge|J|+f-|U|$, the number excluded is at most
\begin{align*}
 2q|J|+q|U|+qf-2(|J|+f-|U|)
  &=(2q-2)|J|+(q+2)|U|+(q-2)f\\
  &\le (2q-2)|J|+2q|U|\\
  &< |J||U|.
\end{align*}
Here $q\ge2$ and $f\le|U|$ give the second line. Dividing by
$|J||U|$ reduces the last inequality to \eqref{eq:threshold}, since
$|U|\ge u$ and $|J|\ge a$. A suitable pair exists.
\end{proof}

\section{The contraction that measures the deficit}\label{sec:strategy}

If the local repair fails, at most $L$ occurrences lie outside the
column's span. The same bound holds for every hyperplane containing
the column. We show that all hyperplanes with this property share a
flat of large rank.

For either input of Section~\ref{sec:repair}, call a hyperplane $H$
\emph{dense} if $w(E\sm H)\le L$. Write
\[
         F=\bigcap_{H\text{ dense}}H,\qquad d=n-r(F),
\]
with $F=E$ if there are no dense hyperplanes.

\begin{lemma}\label{lem:codim}
We have $d\le q$. In fact any intersection of at most $q+1$ dense
hyperplanes has rank at least $n-q$.
\end{lemma}
\begin{proof}
Set $b_0=(q+1)(2q-1)\le N(q)$. Each of at most $q+1$ dense
hyperplanes misses at most $L$ occurrences, so the intersection
contains at least $nk-(q+1)L$ occurrences. We claim that
\begin{equation}\label{eq:budget}
              nk-(q+1)L > \kappa(n-q-1).
\end{equation}
To verify the inequality, first take $h=0$. The left side is then
$n+(k-1)(n-b_0)\ge n$. If $h>0$ we have $k=n$, and the same expression
$nk-(q+1)L$ becomes
\[
 n\bigl(n-b_0-(q+1)h\bigr)+b_0\ge 2nh+b_0>\kappa n,
\]
since $n-b_0\ge(q+3)h$ and $\kappa=h+1$.

Each symbol contributes at most $\kappa$ occurrences. Thus the
intersection contains at least $n-q$ symbols, and any $n-q$ of them
are independent by girth. To pass to the full intersection, start
with $E$. As long as the current flat strictly contains $F$, intersect
it with a dense hyperplane omitting one of its elements. This gives a
strictly smaller flat and so lowers rank. If $r(F)<n-q$, the rank
would first fall below $n-q$ within $q+1$ steps, contrary to the
count just proved.
\end{proof}

We can now disregard the rank already supplied by $F$. Form the
\emph{contraction} $N=M/F$, the matroid on $E\sm F$ with rank function
\[
 r_N(X)=r_M(X\cup F)-r_M(F).
\]
It has rank $d$ and is loopless because $F$ is a flat. For a column
$C$ call $\bar r(C)=r_N(C\sm F)$ its \emph{projected rank}.
If a new column spans $C$, adjoining $F$ to both preserves this
containment of spans. Thus a repair never decreases a projected rank.
This observation holds with any fixed flat in place of $F$.

In the free array a \emph{packing} in $N$ consists of $k$ disjoint
independent rainbow sets, one for each column. We measure its size by
the number of labels it covers.

\begin{theorem}[Exact reduction]\label{th:exact}
For the free array in Section~\ref{sec:repair}\textup{(a)}, let $b$
be the largest number of labels that can be covered in $N$ by $k$
pairwise disjoint independent rainbow sets. Empty sets are allowed.
Then
\[
                    \boxed{\D=kd-b,\qquad d\le q.}
\]
The identity requires no ordinary partition of the free labels.
\end{theorem}
\begin{proof}
First maximize $\sum_j\bar r(C_j)$ over layouts. A basis of each
$C_j\sm F$ in $N$ gives a packing, so the sum is at most $b$.
Conversely, place the sets of a packing in their respective columns.
They are disjoint and rainbow, so no cell is used twice. Fill the
vacancies in each row with its remaining labels in any order. The
projected rank of each column is at least the number of entries placed
there by the packing. This proves that the maximum is $b$.

Since $\bar r(C)=r(C\cup F)-r(F)$ and $d=n-r(F)$, the deficit
of an individual column splits into two terms,
\begin{equation}\label{eq:gap}
 n-r(C)=d-\bar r(C)+r(C\cup F)-r(C).
\end{equation}
The last difference measures how much rank $F$ still adds to $C$.
It is nonnegative, so summing gives $\D\ge kd-b$. To attain equality
we need a maximizing layout in which every column spans $F$.

Among layouts attaining the projected maximum, choose one with largest
original rank sum. Suppose some $D$ fails to span $f\in F$. Extend a
basis of $D$ together with $f$ to a basis of $M$, remove $f$ and take
closure. The resulting hyperplane contains $D$ and misses $f$.
Every dense hyperplane contains $F$, so this one has more than $L$
occurrences outside it. At least as many lie outside $\cl D$.
Lemma~\ref{lem:local} therefore increases the original rank sum while
preserving the projected maximum, a contradiction. All the last
differences in \eqref{eq:gap} vanish.
\end{proof}

The same argument works from any starting layout. Repair a column
whenever it fails to span $F$. The rank sum increases at each step
and is at most $nk$. Starting from a packing of size $b'$ thus gives
a layout of deficit at most $kd-b'$. The projected ranks can only
increase, although the labels of the packing may move.

We will also use the lower bound before the full intersection is
known. For any flat $G$ let $d_G=n-r(G)$ and let $b_G$ denote the
packing maximum in $M/G$. The packing argument and \eqref{eq:gap}
give $\D\ge kd_G-b_G$. A layout maximizing the projected rank sum
for $G$ attains this lower bound as soon as every column spans $G$.
Only the argument forcing the columns to span $F$ used the choice
of the dense hyperplanes.

\section{Completing the square}\label{sec:start}

In a square of row bases, every row spans after contraction. We can
therefore choose a basis of the contraction in each row. We first
redistribute these small bases among the columns. We then fill the
vacancies without repeating a symbol in a column. It will follow that
any column still deficient admits a local repair.

In the next lemma we distinguish occurrences, treating occurrences of
the same element as parallel copies. Each occurrence also has a colour.
In the application its colour is its row.

\begin{lemma}\label{lem:small}
Suppose a collection of occurrences is partitioned into $n$ bases of a
rank-$d$ matroid and every colour occurs at most $d$ times in total.
If $n>d(d-1)$, the occurrences can be repartitioned into $n$ bases
with no repeated colour in any basis.
\end{lemma}
\begin{proof}
Suppose a basis $A$ repeats a colour. It uses at most $d-1$ colours.
Each occurs in at most $d$ bases, so at most $d(d-1)$ bases meet
these colours, including $A$ itself. Some basis $B$ therefore
avoids all of them. Choose $x\in A$ of a repeated colour. By the
fundamental circuit of $x$ in $B\cup\{x\}$, the members of $B$ that
$x$ can replace span $x$. They cannot all lie in
$\cl(A\sm\{x\})$, since $x$ lies outside this flat. Choose one, say
$y$, outside it. Exchanging $x$ and $y$ preserves both bases.

The number of distinct colours increases in $A$. It cannot decrease in
$B$, which gains a new colour and loses at most one. The sum of these
numbers over all bases is bounded by $nd$, so the procedure terminates.
\end{proof}

For the rest of this section we use the hypotheses of
Theorem~\ref{th:overlap}, except where we explicitly vary the numerical
bound. We allow a general flat $F$ in the starting layout because the
algorithm will discover the relevant hyperplanes one at a time.

\begin{lemma}[Starting layout]\label{lem:start}
For any flat $F$ of rank at least $n-q$ there is a proper layout in
which $r(F\cup C)=n$ for every column $C$.
\end{lemma}
\begin{proof}
Put $d=n-r(F)\le q$. Since $r(F\cup R_i)=n$, the symbols of row
$R_i$ outside $F$ span $M/F$. Choose
$d$ entries outside $F$ in each row by successively increasing their
rank in $M/F$, taking none if $d=0$. Colour each chosen occurrence by
its row. Every colour occurs $d$ times. Since $n>q(q-1)\ge d(d-1)$,
Lemma~\ref{lem:small} repartitions the chosen entries into $n$ bases
of $M/F$ with distinct colours in each.

Place one of these bases in each column, keeping entries in their own
rows. Call the occupied cells \emph{fixed} for this proof. Each row
and column has $d$ fixed cells. In each column the fixed symbols are
distinct and together with $F$ span $E$. It remains to make the whole
layout proper without disturbing those cells.

Fill each row arbitrarily. If $\kappa=1$, this finishes the proof.
Otherwise we use
\begin{equation}\label{eq:clean}
                   n>3d+4\kappa.
\end{equation}
Indeed $\Nq>3q+4$, and each unit increase in $\kappa$ adds at least
eight to the rank bound in Theorem~\ref{th:overlap}.

Count unordered pairs of equal symbols lying in the same column. If
there is such a pair in a column $D$, at least one of its occurrences
is outside the fixed cells. Write $x$ for its symbol and $i$ for its
row. At least $n-d-\kappa$ columns $A$ lack $x$ and have a nonfixed
cell in row $i$, since at most $\kappa$ columns contain $x$ and at
most $d$ cells of the row are fixed. Their row-$i$ symbols $y$ are
all distinct. If any
such $y$ is absent from $D$, exchanging $x,y$ decreases our count.

Suppose all the candidate symbols occur in $D$. We will first remove
one of them from $D$ by changing another row. To choose it, discard
the following candidates.
\begin{itemize}
\item Discard symbols repeated in $D$. Since $D$ contains at least
$n-d-\kappa$ distinct symbols, at most $d+\kappa$ entries are left
after counting one per symbol. Each repeated symbol costs at least
one such entry.
\item Discard symbols fixed in $D$. This costs at most $d$ candidates.
\item For each remaining $y$, consider the row $j$ of its unique
occurrence in $D$. Discard $y$ if $|R_j\cap D|>n/2$, viewing $D$ as
a set of symbols. Since $\sum_j|R_j\cap D|\le n\kappa$, at most
$2\kappa$ rows have this property, and each costs at most one candidate.
\end{itemize}
At least $n-3d-4\kappa>0$ candidates remain by \eqref{eq:clean}.

Fix one such $y$ and the corresponding $A,j$. We have $j\ne i$,
and at least $n/2$ symbols of row $j$ are absent from $D$.
At most $d$ of these symbols occupy fixed cells and at most $\kappa$
lie in columns containing $y$. As $n/2>d+\kappa$, some such symbol
$z$ is nonfixed in a column $P$ lacking $y$. Both $A$ and $D$
contain $y$, so $P$ is distinct from
both. Swap $y,z$ between $D,P$ in row $j$. Now $D$ lacks $y$, so
swap $x,y$ between $D,A$ in row $i$. Neither swap creates an equal
pair, and the second destroys at least one. Repetition gives the
required proper layout.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{th:square} and~\ref{th:overlap}]
Take the intersection $F$ of all dense hyperplanes.
Lemmas~\ref{lem:codim} and~\ref{lem:start} give a proper layout with
$r(F\cup C)=n$ for every $C$. We can now move even the entries fixed
in the preceding proof, since preserving column spans preserves this
equality. If a column $D$ is deficient, a hyperplane containing $D$
must omit some element of $F$. It cannot be dense, so
$w(E\sm\cl D)>L$. Lemma~\ref{lem:local} increases the rank sum.
That sum is at most $n^2$, so eventually every column is a basis.
The disjoint case follows by setting $\kappa=1$. We give the
polynomial construction next.
\end{proof}

\subsection{A rank-oracle algorithm}\label{sec:oracle}

Two kinds of rank queries suffice to recover the symbols and compute
closures. Since the union of the row bases has no loops, a pair of
distinct elements has rank one exactly when the elements are parallel.
To compute a closure, test which single elements can be added without
increasing rank.

We can avoid listing the dense hyperplanes. Start with $F=E$, and at
each stage form the layout of Lemma~\ref{lem:start} for the current
$F$. While some column $D$ is deficient, apply the tests in the proof
of Lemma~\ref{lem:local}. If they give a repair, perform it. Every
column continues to span together with $F$.

If the tests give $w(E\sm\cl D)\le L$, add elements greedily to $D$
until the rank is $n-1$ and take closure. The resulting hyperplane $H$
is dense and omits part of $F$, since $r(D\cup F)=n$. Replace $F$ by
$F\cap H$ and start a new stage with a fresh layout. Each restart
strictly lowers $r(F)$. After $q+1$ restarts the intersection of
those $q+1$ dense hyperplanes would have rank at most $n-q-1$,
contradicting the count \eqref{eq:budget} in
Lemma~\ref{lem:codim}. That lemma also gives
$r(F)\ge n-q$ at the start of each stage.

In one stage Lemma~\ref{lem:small} uses at most $nd$ exchanges, and
the equal-pair count in Lemma~\ref{lem:start} decreases at most
$n\binom n2$ times. At most $n^2$ repairs follow. Each rank query
in $M/F$ uses the contraction formula. In a repair we can minimize
the auxiliary intersection sum by checking all pairs of available
columns, and search all triples of row indices. Thus the number of
queries and the work between queries are polynomial in $n$, even
when $q$ varies. This proves the
algorithmic assertion under the stated girth promise.

\subsection{A more flexible numerical criterion}\label{sec:flex}

In the proof of Lemma~\ref{lem:local} we asked for $q+1$ candidate
rows in $B$. Requiring more candidates improves the lower bound on
$|J|$ but increases the number of occurrences a dense hyperplane may
miss. The next criterion lets us make this choice using information
about the hyperplanes of a particular matroid.

\begin{proposition}\label{prop:general}
Use the setting of Theorem~\ref{th:overlap} with its girth hypothesis but without its numerical rank bound.
Assume $n\ge4$, and if $\kappa>1$ assume also $n\ge12$ and $n>3q+4\kappa$.
Choose an integer $q<m\le n$ and put
\[
 \begin{aligned}
 h&=\kappa-1,\qquad u=n-8h,\\
 a&=u-\left\lfloor\frac{qm}{m-q}\right\rfloor,
 \qquad L_m=(n-1)(q+m-2)+nh.
 \end{aligned}
\]
Suppose $a\ge q$ and $(2q-2)/u+2q/a<1$.
Let $F_m$ be the intersection of the hyperplanes missing at most $L_m$
occurrences, and put $d=n-r(F_m)$. A rainbow decomposition exists if
\[
 n>d(d-1)\qquad\text{and, if }\kappa>1,\qquad n>3d+4\kappa .
\]
In particular it suffices that $n>q(q-1)$ and
$n^2-(q+1)L_m>\kappa(n-q-1)$ under the preceding assumptions.
\end{proposition}
\begin{proof}
Use $|I|\ge m$ in place of $|I|\ge q+1$. If no column supplies $m$
candidates, we count at most $(m-1)+(q-1)$ indices per other column,
together with at most $nh$ repetitions. This gives $L_m$. Otherwise
\[
 |U\sm J|\le\frac{q|I|}{|I|-q}\le\frac{qm}{m-q},
\]
so $|J|\ge a$ by integrality. When $h>0$ the average bounding the
auxiliary intersections is at most $4h$ for $n\ge12$. The remaining
tests in the repair proof use only the assumed bounds on $a,u$.

The proof of Lemma~\ref{lem:start} uses $d\le q$ only to deduce the
two inequalities on $d$ stated here. Apply that proof to $F_m$.
Each deficient column spans together with $F_m$, so a hyperplane
through it misses some member of $F_m$ and hence more than $L_m$
occurrences. The modified repair therefore applies until all columns
are bases. For the final sufficient condition, the intersection
count of Lemma~\ref{lem:codim} with $L_m$ gives $d\le q$. The
assumed bounds $n>q(q-1)$ and, for $\kappa>1$, $n>3q+4\kappa$
then imply the two required inequalities.
\end{proof}

\begin{corollary}
For disjoint bases of girth at least $n-q+1$ on their union, suppose
$n\ge6q$. If every hyperplane misses more than $(n-1)(3q-2)$
elements of the union, then there is a rainbow decomposition.
\end{corollary}
\begin{proof}
Take $m=2q$. Then $u=n$, $a=n-2q\ge4q$ and
$(2q-2)/u+2q/a<1/3+1/2<1$. No hyperplane qualifies for the
intersection, so $F_m=E$ and $d=0$.
\end{proof}

\section{Four or more free columns at girth at least \texorpdfstring{$n-2$}{n-2}}\label{sec:three}

Suppose the free labels partition into $k$ ordinary bases. Each of
these bases spans the contraction $N=M/F$ of Section~\ref{sec:strategy}.
Choose a basis of $N$ from each and let $Y$ be the union of the chosen
bases. Then $|Y|=kd$, and each row contributes at most $k$ labels.
In the square we chose a small basis \emph{from each row}. Here one
small basis may draw several labels from the same row. We must decide
how many of the $kd$ labels we can keep when we impose the row condition.

\subsection{Bases of rank at most three}

The first two ranks require only that no column repeat a row or a
point. In rank three a column can still fail if its three distinct
points lie on a line.

\begin{lemma}\label{lem:three}
Let a rank-$d$ matroid on $Y$ be partitioned into $k$ bases, and let
the labels also be partitioned into rows of size at most $k$. If
$d\le2$ then $Y$ partitions into $k$ rainbow bases. If $d=3$ then
$Y$ partitions into $k$ rainbow triples on three distinct points each,
all independent except possibly one of rank two.
\end{lemma}
\begin{proof}
For $d=0$ take empty sets. Otherwise the ordinary bases cover $Y$, so
there are no loops. Make a bipartite multigraph with rows on one side
and points on the other. Each label gives an edge from its row to its
point. Row degrees are at most $k$ by assumption. Point degrees are
at most $k$ because each of the given bases uses a point at most once.

Colour the edges with $k$ colours, one for each intended column, so
that edges meeting at a vertex have different colours. To do this,
equalize the two vertex counts with isolated vertices. The two sides
now have the same total shortfall from degree $k$. Pair the missing
degrees across the sides by adding edges. In the resulting $k$-regular
multigraph any set of $s$ left vertices has at least $s$ neighbours,
since each neighbour receives at most $k$ of the $ks$ edges.

This is Hall's condition for a perfect matching, a set of edges
meeting each vertex exactly once. To find one, start with no edges
matched. From an unmatched left vertex follow unmatched edges to the
right and matched edges back to the left. If every reached right
vertex were matched, the reached left vertices would outnumber
their neighbours by one. Thus we find a path to an unmatched right
vertex. Interchanging matched and unmatched edges on this
\emph{augmenting path} increases the matching size by one. Continue
until it is perfect. Give the matching one colour and remove it.
Repeat at each lower positive degree, then discard the added edges
and vertices.

We also need each colour to have size $d$. The edges of any two
colours form alternating paths and cycles, including possible cycles
of length two. If the colour sizes differ by at least two, some path
has one extra edge of the larger colour. Interchanging the colours
along this path preserves the vertex conditions. For sizes $a\ge b+2$
the change in the sum of their squares is $-2(a-b-1)<0$. At
termination all sizes differ by at most one, and their average is the
integer $d$. This gives the desired bases for $d\le2$.

Let $d=3$. Among colourings satisfying these conditions and having
equal sizes, minimize the number of dependent triples. Call such a
triple \emph{bad}. To exchange entries between two triples, first match
entries from equal rows, then match the rest arbitrarily. A matched
exchange either leaves both row sets unchanged or introduces in each
triple a row absent from it. We check the points separately.

If two bad triples lie on different lines, the lines share at most
one point. At least two labels of each triple therefore lie outside
the other's line. Of the three matched pairs, at least two have
this property on each side, so one has it on both. Exchanging it makes both
triples independent, since each keeps two distinct points on its
own line and gains a label off it. Hence all bad triples, if any,
lie on a single line $H$.

Suppose there are at least two. Each ordinary basis contributes a
label outside $H$, so at least $k$ labels lie outside $H$ in the
$k-2$ or fewer remaining triples. This is already impossible if
$k=2$. Otherwise some triple $U$ contains at least two such labels.
Match $U$ to a bad triple $T$.
\begin{itemize}
\item If exactly two members of $U$ lie outside $H$, choose one whose
partner in $T$ is not parallel to the third member of $U$. This is
possible because the partners are at distinct points. After the
exchange each triple has two distinct points on $H$ and one outside.
\item If all three members lie outside $H$, exchange any matched pair.
This repairs $T$ and leaves three distinct points in $U$. If $U$ is
now bad, its line differs from $H$, since it still has two labels
outside $H$. Match it afresh to a second bad triple on $H$ and
apply the preceding argument for different lines.
\end{itemize}
Both cases contradict minimality.
\end{proof}

\begin{proof}[Proof of the upper bounds in Theorem~\ref{th:boundary}\textup{(i),(ii)}]
At girth at least $n-1$, take $q=2$ in Theorem~\ref{th:exact}.
Then $d\le2$, and Lemma~\ref{lem:three} applied to the restriction
$N|Y$ gives $b=kd$. At girth at least $n-2$, take $q=3$. The only
additional case is $d=3$. Deleting one label from the bad triple,
if there is one, leaves an independent pair, so $b\ge3k-1$.
Substitute in $\D=kd-b$.
\end{proof}

\begin{remark}\label{rem:poly}
Given the ordinary partition and a rank oracle, we can attain the
guarantees zero for $q=2$ and at most one for $q=3$ in polynomial
time, even when $k$ varies. Start with $G=E$. Choose one basis of
$M/G$ from each given basis and apply Lemma~\ref{lem:three}. Perfect
matchings can be found by augmenting paths, and the balancing steps
decrease an integer initially at most $(3k)^2$. In rank three, while
at least two bad triples remain, the proof gives one or two exchanges
that strictly reduce their number. Stop as soon as at most one
remains. This needs at most $k$ rounds and suffices for the bound of
one. Place the resulting sets in the columns and fill the vacant
cells within rows.

The sum of projected deficits is already within the desired bound,
since a bad triple on three distinct points has rank two.
If the actual deficit exceeds the bound, \eqref{eq:gap} with $G$ in
place of $F$ gives a column $D$ and an $f\in G\sm\cl D$. Try a local
repair. In the small-complement case, take a hyperplane through $D$
missing $f$ as in Theorem~\ref{th:exact}. It is dense. Intersect $G$
with it and restart. Lemma~\ref{lem:codim} allows at most $q$ restarts.
Between restarts every repair preserves the projected lower bounds
and increases the original rank sum. When the guarantee is one, this
procedure alone need not decide whether zero is attainable.
\end{remark}

\subsection{When a single prescribed column is harmless}

When $k=n-1$ and the free rows are independent, each row must still
have rank at least two after a contraction to rank three. To use this
observation we show that a failure in rank three forces most labels
into very few rows. The argument adapts the forced exchanges in
Lin's paving proof~\cite[Sects.~3 and 5]{Lin3}. We allow parallel
labels and must account for any labels left outside the chosen bases.

\begin{lemma}[Concentration in four rows]\label{lem:concentration}
Let $N$ be a loopless rank-three matroid with labels assigned to rows
of size at most $k$, where $k\ge2$. Suppose $N$ contains $k$ disjoint
ordinary bases but no $k$ disjoint rainbow bases. Then $N$ has exactly
$3k$ labels, and some set of at most four rows contains all but at most
$k-2$ of them.
\end{lemma}
\begin{proof}
Let $Y$ be the union of $k$ disjoint ordinary bases. By
Lemma~\ref{lem:three} and the assumed failure, $Y$ has a partition
into rainbow triples with exactly one bad triple $T$. Its three
distinct points lie on a line $H$. Two observations hold for
\emph{every} such partition.

First, no other triple has exactly two labels outside $H$. The first
exchange in the case analysis of Lemma~\ref{lem:three} would repair
$T$ and keep that triple independent.

Second, suppose $D$ is a triple wholly outside $H$. Match $D$ to $T$
by pairing equal rows first. For each matched pair $x\in T$, $z\in D$
we must have
\[
                       x\in\cl_N(D\sm\{z\}).
\]
Otherwise the exchange gives $k$ rainbow bases. The line on the right
differs from $H$ and meets $H$ in at most one point. Hence even if we
vary the matching, $z$ has only one possible partner among the three
distinct points of $T$. In particular $D$ and $T$ share at least two
rows. Otherwise, after pairing equal rows we could interchange two
remaining partners while respecting the rows. This would give one
$z$ two possible partners at distinct points of $T$.

At least $k$ members of $Y$ lie outside $H$, since each ordinary basis
meets its complement. They lie in $k-1$ triples, so the first
observation supplies a triple $D$ wholly outside $H$. Write
$T=\{x_1,x_2,x_3\}$ and $D=\{z_1,z_2,z_3\}$ in matched order.
Their set $R$ of rows has size at most four. Consider the three lines
\[
                 H_i=\cl_N(D\sm\{z_i\})\qquad(1\le i\le3).
\]
Starting each time from the original partition, exchange $x_i,z_i$.
The new $T$ is independent and the new $D$ is the unique bad triple.
It has three distinct points on $H_i$ because its two retained
members are independent and outside $H$, whereas $x_i$ lies on $H$.
Thus we have four partitions,
one for each of $H,H_1,H_2,H_3$, with all rows of the bad triple
in $R$.

No label lies on three of these lines. Indeed $H\cap H_i$ is the
point of $x_i$, and $H_i\cap H_j$ for $i\ne j$ is the point of the
remaining member of $D$, since $D$ is independent. The three points
of $D$ are distinct and all lie outside $H$. Now a label outside
$Y$ would have to lie on all four lines. If it missed one, insert it
in the corresponding bad triple, removing the member of its row if
present and any member otherwise. The two retained points span that
line, so this gives $k$ disjoint rainbow bases. Consequently $Y$
contains all the labels of $N$.

Each of the $k-2$ other triples $U$ is independent and unchanged in
all four partitions. It meets each of the four lines in zero or two
labels. An intersection of size one violates the first observation,
and one of size three violates independence. The three labels of $U$
give at most six incidences with the lines, so $U$ misses some line.
Apply the second observation in that partition. At least two rows of
$U$ belong to $R$, leaving at most one label per such triple outside
$R$. This proves the bound.
\end{proof}

If completion fails in Theorem~\ref{th:boundary}\textup{(ii)}, then
$d=3$ by Lemma~\ref{lem:three}, and $N$ has no packing of $k$ rainbow
bases by Theorem~\ref{th:exact}. Lemma~\ref{lem:concentration} leaves
exactly $3k$ labels outside $F$. Hence $r(F)=n-3$ and $|F|=k(n-3)$.
Every basis in any ordinary partition uses at most $n-3$ labels of
$F$, so each meets $F$ in a basis of $F$.

\begin{proof}[Proof of the one-column assertion of Theorem~\ref{th:boundary}\textup{(ii)}]
Suppose $k=n-1$, the free rows are independent and completion fails.
Then $d=3$ and each row $R_i$ satisfies
\[
 r_N(R_i\sm F)=r_M(R_i\cup F)-r_M(F)\ge(n-1)-(n-3)=2.
\]
Outside any four rows there are therefore at least $2(n-4)>k-2$
labels in $N$, contradicting Lemma~\ref{lem:concentration}.
\end{proof}

Now suppose $k=n-2$ and again assume that \emph{every} free row is
independent. If completion fails, each row has projected rank at
least $(n-2)-(n-3)=1$. Enlarge the set of rows in
Lemma~\ref{lem:concentration} to four if necessary. The other $n-4$
rows supply at least $n-4=k-2$ labels outside $F$ and the lemma
allows at most that many. Each therefore supplies exactly one.
The examples in the next section realize this distribution.

The one-column argument is constructive as well. Return to $k=n-1$.
At each stage of Remark~\ref{rem:poly} seek a full projected packing
and use zero as the target deficit. Only $n-r(G)=3$ with one bad
triple needs further work. Try the exchanges with triples having
exactly two labels off its line. If none works, choose a triple $D$
wholly off the line, which exists by the count in
Lemma~\ref{lem:concentration}. Try every single exchange allowed by
pairing equal rows first. If these all fail, $D$ and the bad triple
share at least two rows. Use one matching to form the three further
partitions in that proof.

In each of the four partitions test unused labels of $M/G$ off the
bad line and all matched exchanges between the bad triple and every
other triple. There are at most six matchings per pair of triples.
If all tests fail, both observations of Lemma~\ref{lem:concentration}
hold in these four partitions. Its incidence count now gives the
same four-row bound, contradicting the projected rank of the rows
with $G$ in place of $F$. This is a polynomial search, and a
successful test gives the full packing for the current stage.

\section{Realizing the deficit in a square}\label{sec:lift}

Restricting the contraction to the $kd$ labels of the chosen bases
can only decrease the maximum packing size. This suggests a converse
question. Given $k$ ordinary bases of small rank with their row
assignments, can we realize the entire instance as the contraction
of a free array? We first do
this when at least $q$ columns can be prescribed. We then treat the
rank-three example separately, where two prescribed columns suffice.

\begin{proposition}[Realization]\label{prop:lift}
Let $n\ge N(q)$, $4\le k\le n-q$ and $1\le d\le q$. Suppose a
rank-$d$ matroid $P$ on $kd$ labels $Y$ is partitioned into $k$ bases.
Assign its labels to at most $n$ rows of size at most $k$. There is a
rank-$n$ square of girth $n-d+1$ with $n-k$ prescribed rainbow bases
and an ordinary partition of the remaining labels into $k$ bases.
In the free array, the contraction of Theorem~\ref{th:exact} is
precisely $P$ with the given rows. The square has a full solution if
the prescriptions are dropped.
\end{proposition}
\begin{proof}
Write $s=n-k$ and $m=n-d$. We describe a rank-$d$ matroid on all
$n^2$ labels, called the \emph{projection}, and then raise its rank
to $n$. A set of $n$ labels will be a basis in the new matroid exactly
when it spans the projection.

\name{The projection}
Add empty rows as needed to reach $n$ rows. Fill each row to $k$ free
positions with new labels that are loops in the projection. Their set
$O$ has size $nk-kd=km$. Choose a basis $e_0,\ldots,e_{d-1}$ of $P$.
Number the rows and prescribed columns from zero. In prescribed column
$j$ of row $i$ put a new label parallel in the projection to
$e_{(i+j)\bmod d}$. Thus the projection extends $P$ by loops and
parallel copies. Write $\rho$ for its rank function.

\name{Raising the rank}
Allow up to $m$ units of nullity in the projection. On the same labels
define
\begin{equation}\label{eq:lift}
        X\text{ independent}\quad\Longleftrightarrow\quad
                       |X|-\rho(X)\le m .
\end{equation}
Projected nullity is nondecreasing under inclusion, so subsets of
independent sets remain independent. For augmentation, let $I,J$
satisfy \eqref{eq:lift} with $|I|<|J|$. If $|I|-\rho(I)<m$, any
label of $J\sm I$ can be added to $I$. If equality holds, then
$\rho(J)\ge|J|-m>\rho(I)$, so some label of $J$ increases the
projected rank of $I$. Adding it leaves the nullity unchanged.
This proves the matroid axioms. In any $X$ we may take a projected
basis and then up to $m$ further labels, and \eqref{eq:lift} permits
no more. Hence
\[
                        r(X)=\min\{|X|,m+\rho(X)\}.
\]

This construction also has a dual description. The \emph{dual} of a
matroid has as bases the complements of its bases. \emph{Truncation}
to rank $t$ retains just the independent sets of size at most $t$.
A set of $n$ labels spans the projection precisely when it contains
a projected basis, or equivalently when its complement lies in a
dual basis. This complement has size $n^2-n$, so it is then a basis
of the dual truncated to that rank. Thus we can dualize the
projection, truncate to rank $n^2-n$ and dualize again. Mira uses this
operation to raise girth while retaining a problem about exchanging
two bases one pair at a time~\cite{Mira}.

\name{The prescribed and free columns}
The rank formula gives rank $n$. Every set of at most $m$ labels is
independent. There are $km\ge m+1$ padding labels, and any $m+1$
of them form a circuit. Hence the girth is $m+1$ even in the free
restriction. Every row and every
prescribed column contains all $d$ basis types in projection, since
$s\ge d$ and $n\ge d$. They are therefore bases. Adding $m$ distinct
padding labels to each of the given bases of $P$, using $O$ once,
gives the required ordinary partition.

\name{Recovering the contraction}
Work in the free restriction. The padding labels form a flat $O$ of
rank $m$, since $P$ is loopless. For $X\subseteq Y$ the formula gives
$r(O\cup X)=m+\rho(X)$, so contracting $O$ recovers $P$. We must
still show that $O$ is the particular flat $F$ of
Theorem~\ref{th:exact}.

Every dense hyperplane contains at least
$nk-(k-1)(2q-1)=n+(k-1)(n-2q+1)>n-1$ labels, so it is dependent.
For any dependent set the rank formula
gives $r(X)=m+\rho(X)$, unchanged on adjoining padding labels. Thus
every dense hyperplane contains $O$. Conversely, for each hyperplane
of $P$, its union with $O$ is a hyperplane of the free restriction
and misses at most $kd\le kq\le(k-1)(2q-1)$ labels. The last
inequality follows from $(k-2)(q-1)\ge1$. These hyperplanes are
dense. Their intersection is $O$ because each nonloop of $P$ is
omitted by some hyperplane. This proves $F=O$.

\name{Removing the prescriptions}
In the prescribed part of each row mark one occurrence of each type
$e_j$, $0\le j<d$. Move the marked occurrence of type $e_j$ in row
$i$ to column $(i+j)\bmod n$, now numbering all columns from zero.
The destinations are distinct within each row, and each type occurs
in every column. Fill the remaining cells within rows. Every column
spans the projection, giving an unrestricted solution.
\end{proof}

\begin{corollary}\label{cor:worst}
For $n\ge N(q)$ and $4\le k\le n-q$, the largest possible deficit
under the hypotheses of Theorem~\ref{th:boundary}\textup{(iii)}
equals the maximum of $kd-b(P)$ over the inputs to
Proposition~\ref{prop:lift}, where $b(P)$ is the largest size of a
packing of $k$ disjoint independent rainbow sets in $P$. The same
maximum is attained among free arrays of solvable squares.
\end{corollary}
\begin{proof}
For an arbitrary free array in the stated range, restrict $M/F$ to
the union $Y$ chosen in Section~\ref{sec:three}. This retains its
rank $d$ and can only decrease the packing number. Thus for $d>0$
the new instance bounds the original deficit from above by
Theorem~\ref{th:exact}. Rank zero gives deficit zero. Conversely,
Proposition~\ref{prop:lift} realizes every listed instance in a
solvable square, with deficit exactly $kd-b(P)$.
\end{proof}

\subsection{The four-vertex example}

For $k\ge2$, work over $\mathbb Q$ with basis $e_0,e_1,e_2$ and use
indices modulo three. In row $i$ put $k-1$ copies of $e_i$ and one
label of type
\[
                         z_i=e_{i+1}-e_{i+2}.
\]
To see the graph behind these vectors, take a central vertex and
three other vertices numbered $0,1,2$. The spokes have vectors $e_i$,
and the edge opposite spoke $i$ has vector $z_i$, up to orientation.
Independent edge sets in the \emph{cycle matroid} of a graph are
forests. The vectors above represent this matroid for the complete
graph $K_4$ with its spokes repeated. Indeed a cycle gives a signed
sum of zero, including a cycle of two parallel edges. In a nonempty
forest a leaf other than the centre has a coordinate used by just
one edge, so deleting leaf edges proves independence. These are Lin's three
groups~\cite[Sect.~2]{Lin9}. For $k=2$ the rows are the classical
pairs of opposite edges~\cite{HKL,BS}. For larger $k$ a row can be
dependent.

An ordinary partition into bases is
\[
       (e_0,z_0,e_1),\qquad (z_1,e_2,z_2),\qquad
                 k-2\text{ copies of }(e_0,e_1,e_2).
\]
The first triple spans $e_2=e_1-z_0$. From the second we recover
$e_0=e_2-z_1$ and $e_1=e_0-z_2$. Thus both are bases, and the list
uses every label once, also when $k=2$.
A rainbow triple containing just one difference $z_i$ has the two
units that span it. A triple containing all three differences is also
dependent, since they sum to zero. Thus each rainbow basis uses an
even number of differences. There are three differences in total.
Putting them together in one column and the units in the others
attains deficit one, since the differences have rank two. The nullity
is $3k-3$. This is the example needed for sharpness in
Theorem~\ref{th:null}.

\begin{proof}[Sharpness in Theorem~\ref{th:boundary}\textup{(ii)}]
Let $n\ge20$, $4\le k\le n-2$ and $s=n-k$. For $s=2$ the preceding
realization would ask for three prescribed positions per row. Instead
we split one of the three groups into separate rows as in
Lin~\cite[Sect.~3]{Lin9}, and use \eqref{eq:lift} with $d=3$.
The table specifies the projection of every entry. Each occurrence is
a fresh label, a zero denotes a projected loop, and $0\le j<s$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Rows & Free projections & Prescribed projection at $j$\\
\midrule
$A$ & $k-1$ copies of $e_0$ and $z_0$ & $e_2$\\
$B$ & $k-1$ copies of $e_1$ and $z_1$ & $e_2$\\
$U_h$, $0\le h\le k-2$ & $e_2$ and $k-1$ zeros & $e_{(j+h)\bmod 2}$\\
$W$ & $z_2$ and $k-1$ zeros & $e_{2(j\bmod 2)}$\\
$s-2$ further rows & $k$ zeros & $e_{j\bmod 3}$\\
\bottomrule
\end{tabular}
\end{center}
There are $2+(k-1)+1+(s-2)=n$ rows. Rows $A$ and $B$ each have a
unit, a difference and the prescribed $e_2$ spanning the projection.
In $U_h$ the prescribed entries supply $e_0,e_1$, and in $W$ they
supply $e_0,e_2$. These suffice together with $e_2$ and $z_2$,
respectively. Further rows occur only for $s\ge3$, when each contains
all three units. Every prescribed column already contains all three
units in rows $B,U_0,U_1$. Thus all rows and prescribed columns are
bases.

Write $O$ for the $k(n-3)$ padding labels. The square and the free
restriction both have girth $n-2$ by the rank formula. Padding the
ordinary partition displayed above gives $k$ ordinary bases. The
argument identifying $F=O$ in Proposition~\ref{prop:lift} applies
with $q=d=3$ even for $s=2$, since it uses only the free restriction.
For $k=n-2$ the four rows $A,B,U_0,W$ leave exactly one label
outside $F$ in each of the other rows, as in Section~\ref{sec:three}.

A free basis column needs at least three
nonzero projections. Since there are exactly $3k$ such entries, a
completion would use exactly three per column. Rows $A$ and $B$
supply two, forcing the third to come from the split group. The parity
argument still applies.

To attain deficit one, put $z_0,z_1,z_2$ together. In each of the
other $k-1$ columns put a copy of $e_0$ from $A$ and a copy of $e_1$
from $B$. Distribute the $k-1$ copies of $e_2$ from the rows $U_h$
one to each of these columns. Fill the vacancies with zeros in their
own rows. The column
of differences has rank $(n-3)+2=n-1$ and all other columns have
rank $n$. Now release \emph{any one}
prescribed column and exchange its entry in row $A$ with $z_0$.
The two remaining differences span the plane of coordinate sum zero,
and the incoming $e_2$ lies outside that plane. The released column
still spans by rows $B,U_0,U_1$. All other columns are unchanged.
This also gives a full solution without prescriptions.
\end{proof}

\subsection{Comparison with structural hypotheses}

Consider the full squares just constructed. Their girth $n-2$ makes
them simple, so their $n^2$ labels give $n^2$ parallel classes. This
exceeds the bound $(1+10^{-6})n$ in Lin's large-rank
theorem~\cite[Theorem~1.1]{Lin2}. The same girth excludes paving.
The dual also fails to be paving. Indeed the set of labels projecting
into the plane spanned by $e_0,e_1$ is a hyperplane by the rank
formula. Indeed its projected rank is two and any label outside
raises this to three. It contains the padding set $O$, of size
$k(n-3)>n$, so these ranks give lifted ranks $n-1$ and $n$.
The complement of a hyperplane is a circuit of the dual, here of
size less than its rank $n^2-n$.

A flat is \emph{cyclic} if it is a union of circuits. A matroid is
\emph{connected} if its elements are linked by chains of intersecting
circuits. For a connected matroid, the split condition says that no
two nonempty proper cyclic flats are strictly nested
\cite[Definition~2.1]{FS}. Here $O$ and the union of $O$ with all
copies of $e_0$ are strictly nested nonempty proper flats. Their
ranks are $n-3$ and $n-2$, respectively, and adjoining any outside
label increases the corresponding projected and lifted ranks.
Both are cyclic. Any $n-2$ padding labels form a circuit, as do $n-3$ padding
labels together with two copies of a unit. Also, $n-3$ padding labels
together with $z_i,e_{i+1},e_{i+2}$ form a circuit. In each case the
projected nullity exceeds $n-3$ by one and drops by one on deleting
any label. These circuits link every label to $O$, proving
connectedness. Thus the sharpness examples also lie outside the split
and paving cases of Lin~\cite[Theorems~1.1 and~1.2]{Lin4}.

\section{Computing the minimum deficit}\label{sec:algorithm}

To optimize the deficit we need to solve a packing problem in a
contraction. The rank bound $d\le q$ alone gives no bound on how many
labels we must consider. The construction of the flat gives one.
Each time we intersect with a dense hyperplane, at most $L$ more
labels lie outside the intersection.

\begin{proposition}\label{prop:fpt}
For a free array with $4\le k\le n$, $n\ge N(q)$ and
$g(M)\ge n-q+1$, a rank oracle suffices to find an optimal layout in
\[
             (k+1)^{q(k-1)(2q-1)}(nk)^{O(1)}
\]
time, counting each oracle call as one step.
\end{proposition}
\begin{proof}
As in Section~\ref{sec:oracle}, start with $G=E$ and intersect with
dense hyperplanes as needed. By Lemma~\ref{lem:codim} there can be at
most $q$ strict drops in rank. Thus $d_G=n-r(G)\le q$, and at most
$qL$ labels lie outside $G$, where $L=(k-1)(2q-1)$.

At the beginning of a stage, assign each label outside $G$ to one of
$k$ columns or leave it unused. Enumerate these assignments, testing
row distinctness and independence in $M/G$ in each column. Keep a
largest feasible packing. Extend it to a layout by filling the vacant
cells within each row. By the packing argument in
Theorem~\ref{th:exact}, this maximizes the projected rank sum for $G$.

Let $b_G$ be the packing size just found. Every layout has deficit
at least $kd_G-b_G$ by \eqref{eq:gap} with $G$ in place of $F$.
If every column spans $G$, our layout attains that lower bound, so
we can return it even if $G$ is larger than $F$. Otherwise choose a column $D$
and $f\in G\sm\cl D$. A local repair preserves the projected maximum
and increases the original rank sum. If Lemma~\ref{lem:local} gives
the small-complement alternative, construct a hyperplane through $D$
missing $f$ as in the proof of Theorem~\ref{th:exact}. This hyperplane
is dense. Intersect $G$ with it and restart. The intersection omits
$f$ and so has smaller rank.

Each of at most $q+1$ stages examines at most $(k+1)^{qL}$ assignments
and performs at most $nk$ repairs. Each projected rank is obtained by
adjoining $G$ and subtracting $r(G)$. All other tests, including the
basis extensions defining hyperplanes, take polynomial time in $nk$.
Since $q<n$, the number of stages is absorbed by the polynomial
factor in the stated bound.
\end{proof}

\subsection{When the projected rank can grow}

For the decision problem we specify the matroid explicitly and also
allow $k=2,3$. The input includes a multigraph, possibly with loops,
with one edge per labelled cell of the square. Its \emph{graphic rank}
$\rho(X)$ is the maximum size of a forest in $X$. Write $d$ for the
rank of the entire edge set. Here $d$ refers to the graph, whether
or not the dense hyperplanes have been defined. We require $d\le n$
and use the lift in \eqref{eq:lift},
whose rank function is
\[
                    r(X)=\min\{|X|,n-d+\rho(X)\}.
\]
The lift itself need not be graphic. The input specifies the prescribed
basis columns and supplies both a solution with all prescriptions
removed and an ordinary partition of the free labels into bases.
These conditions and the row bases can all be checked by graph rank
computations. We reject invalid inputs.

\begin{corollary}\label{cor:np}
Fix integers $k\ge2$ and $a\ge3$. Deciding whether the $k$ free
columns can be completed in this representation is NP-complete even
with $1\le d\le n^{1/a}$ and $n\ge N(\max\{2,d\})$. The girth of
both the full and the free matroid is at least $n-n^{1/a}+1$.
\end{corollary}
\begin{proof}
Every set of at most $n-d$ labels is independent by the rank formula,
so both girths are at least $n-d+1\ge n-n^{1/a}+1$. We can check
$d^a\le n$ and the other input bounds by integer arithmetic. A
certificate for completion lists the permutation of the free labels
in each row. Checking these permutations and the resulting column
ranks takes polynomial time, so the problem is in NP.

For hardness we use a \emph{$k$-multiple tree}, a graph whose edges
partition into $k$ spanning trees. A partition of the edges into colour classes
is given, and a tree is rainbow if its edges have distinct colours.
H\"orsch, Kaiser and Kriesell~\cite[Theorem~1 and Sect.~2.2]{HKK}
prove NP-hardness for every fixed $k\ge2$ even when each colour class
has exactly $k$ edges. We use these instances. We may assume the
graphic rank $d$ is positive, since rank zero is trivial.

We need an ordinary factorization as part of the output. Apply
matroid partition~\cite[Theorem~1.1 and Sect.~3]{Terao} to $k$
copies of the cycle matroid on the same edge set. The algorithm
keeps the independent parts, and forest independence is testable in
polynomial time. Since an ordinary factorization exists, the resulting
forests cover all $kd$ edges. Each has size at most $d$, so each has
size $d$ and is a spanning tree. This also gives a polynomial test
of the input promise if needed.

Use the cycle matroid of the graph as $P$ and take the colour classes
as rows. There are $d$ such rows. Choose
\[
              n=\max\{d^a,N(\max\{2,d\}),d+k\}.
\]
The $n^2$ labelled cells and the two supplied solutions have polynomial
size for fixed $k,a$. Keep the original edges in their rows and
fill the other $n-d$ free rows with graph loops. For prescribed
positions use parallel copies of edges of a fixed spanning tree, in
the cyclic order of Proposition~\ref{prop:lift}. Neither operation
changes the total graphic rank. As $n-k\ge d$, every row and
prescribed column spans the projection. Padding each ordinary
spanning tree with $n-d$ loops gives the ordinary free partition.
Redistributing the marked tree edges as in that proposition gives
the unrestricted solution. All these constructions work for $k=2,3$
as well, since none uses the identification of the dense hyperplanes.

A completed free column must contain at least $d$ original graph
edges to span the projection. Only $kd$ such edges are available,
so each column contains exactly $d$, forming a spanning tree. The
row condition makes it rainbow. Conversely, a rainbow factorization
puts at most one original edge from any row in each free column.
Fill the remaining cells with the padding labels of their rows.
Every column then spans the projection. This proves the equivalence.
\end{proof}

Lin~\cite[Theorem~1.2]{Lin8} proves NP-completeness for two free
columns in the graphic matroid itself, with an unrestricted solution
supplied. In Corollary~\ref{cor:np} the lift gives high girth and
allows $d$ to grow even when the width is fixed.
Proposition~\ref{prop:fpt} gives polynomial time for $k\ge4$ when
both $k$ and $q$ are bounded.

\section{Independent rainbow sets at small nullity}\label{sec:null}

For larger $q$ the contraction may have rank greater than three.
We now ask how many labels we can keep by controlling nullity alone.
In this section and the next we assume $k\ge2$ and impose no girth
condition. A \emph{colour} now specifies a target column. We use
$k$ colours, allowing empty classes. The row rule says that no colour
may occur twice in a row.

Partition the labels of a loopless matroid into rows of size at most
$k$. Also partition the labels into \emph{blocks} so that every
rainbow circuit, that is, every circuit meeting each row at most once,
lies in a single block. One block always suffices. With several blocks
we can bound their nullities separately, allowing arbitrarily large
total nullity in general. In each block $B$ consider the points and
lines of the restriction to $B$. We require
\begin{equation}\label{eq:PL}
     |Q|\le k\quad\text{for every point } Q,\qquad
     |H|\le2k\quad\text{for every line }H .
\end{equation}

\begin{theorem}[Blocks sharing rows]\label{th:block}
The bounds \eqref{eq:PL} are necessary and sufficient for a partition
into $k$ independent rainbow sets under either of the following hypotheses.
\begin{enumerate}[label=\textup{(\alph*)}]
\item All blocks have nullity at most $2k-2$, except that one block
may have nullity at most $3k-4$.
\item $k\ge3$, there are at most $k+1$ rows, and every block has
nullity at most $2k-1$.
\end{enumerate}
There is no restriction on the incidences between the rows and blocks.
\end{theorem}

Necessity follows because one independent colour class uses at most
one label of a point and at most two of a line. For sufficiency it
will be enough to enforce the row rule globally and independence
within each block. Indeed a dependent colour class would contain a
rainbow circuit, which would already be dependent in its own block.

We first divide each block into smaller pieces and give sufficient
tests for independence on them. We then assign colours simultaneously
in all pieces. Some triples, or a single set of size four, may still
be dependent. Section~\ref{sec:paths} repairs these sets while
respecting rows that meet other pieces.

\subsection{Reducing a block to small pieces}

A \emph{piece} consists of labels together with the matroid in which
we test them. As we split a block, this matroid can change by
restriction and contraction. The row of a label never changes. We call
the following two types of pieces \emph{basic}.
\begin{itemize}
\item A \emph{unit piece} has at most $k$ labels. It allows at most
one label of each colour.
\item A \emph{pair piece} has at most $2k$ labels and at most $k$
per point. It allows at most two labels of each colour, and two of
the same colour must lie at distinct points.
\end{itemize}
Both tests ensure independence in a loopless matroid.

For a flat $A$ of a current matroid $P$, split the test between
$P|A$ on $A$ and $P/A$ on the remaining labels. Both matroids are
loopless. If $I$ is independent in $P|A$ and $J$ in $P/A$, then
\[
 r_P(I\cup J)-r_P(I)\ge r_P(A\cup J)-r_P(A)=|J|.
\]
The inequality is rank submodularity applied to $I\cup J$ and $A$,
whose intersection is $I$. Thus $I\cup J$ is independent in $P$.
The contraction formula also gives
\begin{equation}\label{eq:add}
      \nu_{P/A}(J)=\nu_P(A\cup J)-\nu_P(A)
                  \qquad (J\subseteq E(P)\sm A).
\end{equation}
Taking all labels outside $A$ for $J$ shows that nullity is additive
across the split. We also use the correspondence of flats. If $X$ is
a flat of $P/A$, its \emph{lift} $A\cup X$ is a flat of $P$ of rank
$r_P(A)+r_{P/A}(X)$. Indeed, an element outside $A\cup X$ raises
this rank exactly when it raises the rank of $X$ in $P/A$.

A restriction inherits \eqref{eq:PL} because the closure of a point
or line in the parent matroid has the same rank. We check contractions
separately. A point $Q$ has $|Q|=1+\nu(Q)$ and a line $H$ has
$|H|=2+\nu(H)$. Since adding one label increases rank by at most one,
nullity is nondecreasing under inclusion. Thus the line bound is
automatic in any piece of nullity at most $2k-2$.

We argue by induction on the number of labels, writing $r,s$ for
the rank and nullity at the current step. Omit empty pieces. At
ranks one and two the whole ground set is a point or a line,
respectively, so \eqref{eq:PL} permits a unit or pair piece.
For $r\ge3$ proceed as follows.
If some hyperplane has at most $k$ labels outside it, split at the
hyperplane. The contraction has rank one and gives a unit piece.
Apply induction inside the hyperplane, whose nullity is at most $s$.
If there is no such hyperplane, every proper flat $A$ misses at
least $k+1$ labels and
\begin{equation}\label{eq:proper}
                        \nu_P(A)\le s-k.
\end{equation}
Indeed $A$ lies in a hyperplane of size at most $r+s-(k+1)$ and
rank $r-1$. Use monotonicity of nullity inside that hyperplane.

\begin{lemma}[Smaller blocks]\label{lem:smaller}
Suppose $s\le2k-2$, or $k\ge3$ and $s\le2k-1$. A piece satisfying
\eqref{eq:PL} reduces to basic pieces and at most one simple rank-three
piece of size $2k+p$, where $p=1$ or $2$. The case $p=2$ requires
$s=2k-1$. Every line in the rank-three piece misses at least $k+1$
labels.
\end{lemma}
\begin{proof}
We may assume $r\ge3$ and \eqref{eq:proper} by the preliminary
steps. Suppose some circuit has rank at most $r-2$. Split at its
closure $A$, which has $\nu_P(A)\ge1$. Since $P/A$ has rank at least
two, each point $Q$ of $P/A$ lifts to a proper flat of $P$. Thus
\[
 \nu_{P/A}(Q)=\nu_P(A\cup Q)-\nu_P(A)
       \le s-k-\nu_P(A)\le k-2.
\]
The contraction has nullity $s-\nu_P(A)\le2k-2$, so it satisfies
the line bound as well. The restriction has nullity at most
$s-k\le k-1<2k-2$. By induction it can have no retained rank-three
piece, since even the smallest such piece has nullity $2k-2$.
Only the contraction can contribute one, and its nullity rules out
size $2k+2$. Both sides have fewer labels and both inherit the rows.

Otherwise every set of size at most $r-1$ is independent, since a
circuit of size $t$ has rank $t-1$. When $r\ge4$,
\[
                           r+s\le(r-1)k.
\]
It suffices to check $r=4$, where $s\le3k-4$ under either hypothesis,
since the right side grows by $k$ per rank and the left by one.
Divide the labels arbitrarily into at most $r-1$ unit pieces of size
at most $k$. This ends the reduction on this branch. Each colour
uses at most $r-1$ labels in their union and hence is independent
there, even though this last division need not be a split at a flat.

At rank three all pairs are independent. Use a pair piece if the
size is at most $2k$. Otherwise keep the rank-three piece intact.
Its size is $2k+1$ or $2k+2$, with nullity $2k-2$ or $2k-1$,
respectively. It has the asserted line property by the hyperplane
step. Since the nullity never increases along a recursive branch,
size $2k+2$ requires initial nullity $2k-1$.
\end{proof}

\begin{lemma}[One larger block]\label{lem:larger}
Suppose $k\ge3$, $s\le3k-4$ and \eqref{eq:PL} holds. Apart from basic
pieces the reduction needs at most one piece. Its possible types are
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Rank & Size & Guaranteed independence\\
\midrule
3 & $2k+p$, $1\le p<k$ & pairs from distinct points\\
4 & $2k+p$, $1\le p\le k$ & all pairs\\
5 & $3k+1$ & all triples\\
\bottomrule
\end{tabular}
\end{center}
Every proper flat of the retained piece misses at least $k+1$ labels.
\end{lemma}
\begin{proof}
If $s\le2k-2$, Lemma~\ref{lem:smaller} gives at most one nonbasic
piece, of rank three with $p=1$. Every proper flat there lies in a
line. Otherwise apply the preliminary steps. In the remaining case
$r\ge3$ and every proper flat has nullity at most $s-k\le2k-4$
by \eqref{eq:proper}.

Suppose some circuit has closure $A$ of rank at most $r-3$. The
restriction to $A$ yields only basic pieces by
Lemma~\ref{lem:smaller}, since its nullity is at most $2k-4$.
Since $P/A$ has rank at least three, each of its lines lifts to a
proper flat of $P$. By \eqref{eq:add} the line has nullity at most
$2k-4-\nu_P(A)$ in the contraction, so the line bound holds.
If the point bound holds too, split at $A$ and apply induction to
$P/A$, whose nullity is $s-\nu_P(A)<s$.

If a point of $P/A$ has more than $k$ labels, let $B$ be its union
with $A$. This is a flat of $P$, and
\[
   r_P(B)\le r-2,\qquad
   k+1\le \nu_P(A)+k\le\nu_P(B)\le2k-4.
\]
Split at $B$ instead. Its restriction gives only basic pieces. The
contraction $P/B$ has nullity at most $(3k-4)-(k+1)=2k-5$.
Since it has rank at least two, each of its points lifts to a proper
flat and has nullity at most $2k-4-\nu_P(B)\le k-1$. The line bound
is automatic, so Lemma~\ref{lem:smaller} again gives only basic
pieces. With either choice of split at most one branch can retain
a nonbasic piece, and every recursive call has fewer labels.

If there is no circuit of rank at most $r-3$, all sets of size at
most $r-2$ are independent. For $r\ge6$ we have
\[
 (r-2)k-(r+3k-4)=(r-6)(k-1)+k-2\ge0.
\]
Use at most $r-2$ unit pieces, so each colour has at most $r-2$
members in their union.
At rank five the size is at most $3k+1$, so three unit pieces suffice
unless equality holds. At ranks three and four use a pair piece up to
size $2k$. Above this size, $|E(P)|\le r+3k-4$ gives $p\le k-1$
at rank three and $p\le k$ at rank four. Every pair is independent
at rank four. At rank three parallel labels are still possible. The
hyperplane step gives the stated condition on proper flats in all
retained pieces.
\end{proof}

\subsection{One assignment for all rows}

We ask first that each colour occur at most once in every row and at
most once at each point of each piece. For a unit piece treat all its
labels as a single artificial point. Our third requirement is balance
within each piece, meaning that the sizes of its $k$ colour classes
differ by at most one. These conditions suffice for the basic pieces.
In a piece of size $2k+p$ with $1\le p\le k$ they give $p$ triples
and $k-p$ pairs. At size $3k+1$ they give one quartet and $k-1$
triples.

\begin{lemma}\label{lem:balance}
The three initial requirements can be met simultaneously.
\end{lemma}
\begin{proof}
Assign one colour at a time. With $h$ colours left we maintain that
every row and point has at most $h$ unassigned labels. This holds
initially by the row sizes, \eqref{eq:PL} and the reductions.

Construct a directed network with arcs from a source to the rows,
from rows to points, from points to their pieces and from pieces to a
sink. Use one vertex per row across all pieces, but a separate point
vertex for each point in its own piece. Give each unassigned label
its own row-to-point arc of capacity one.
On the arc for a row, point or piece with $u$ unassigned labels
impose lower and upper bounds $\lfloor u/h\rfloor$ and
$\lceil u/h\rceil$. Return the flow from sink to source on an arc
of capacity equal to the total number of unassigned labels.

Sending $1/h$ along the path of each label and returning the total
gives a feasible circulation, a flow with equal inflow and outflow at
every vertex. We can round it without violating the bounds. If any
arcs carry nonintegral flow, no vertex is incident with exactly one
such arc, by conservation. Ignoring directions, these arcs therefore
contain a cycle, possibly a pair of parallel arcs. Traverse the cycle,
increasing flow on forward arcs and decreasing it on backward arcs by
the same amount. Stop when the first flow reaches an adjacent integer.
All bounds are integral, so feasibility is preserved and the number
of nonintegral arcs decreases. Iterate to obtain an integral circulation.

Give the next colour to the labels carrying one unit. Each row and
point is used at most once, and one with $h$ labels is used exactly
once. Thus each has at most $h-1$ labels left. At $h=1$ every remaining
label must be used.

For balance, write $u=ah+b$, $0\le b<h$, in a piece. We prove by
induction on $h$ that $b$ of these $h$ colours get $a+1$ labels each
and the rest get $a$. The case $h=1$ is immediate. For $h>1$ the
next colour gets $a+\epsilon$ labels with $\epsilon\in\{0,1\}$,
and $\epsilon=0$ if $b=0$. This leaves $a(h-1)+b-\epsilon$ labels,
where $0\le b-\epsilon\le h-1$. If $b-\epsilon=h-1$ all remaining
colours get $a+1$ by induction. Otherwise exactly $b-\epsilon$ of
them do. In both cases the desired counts follow.
\end{proof}

\section{Exchanges through the other pieces}\label{sec:paths}

The assignment of Lemma~\ref{lem:balance} solves every basic piece.
To remove a dependence in another piece, we would like to exchange
two colours there. A row through a changed label may meet other
pieces, so we may have to continue the exchange along that row.
Lin~\cite[Sect.~4]{Lin4} uses alternating paths to deal with repeated
elements. Here the tests along a path can belong to different
restrictions and contractions.

Throughout this section, including the next lemma, we start each
exchange with a colouring satisfying the row rule. Call the piece
where we want to make a change the \emph{target}. To \emph{flip} a
set of red and blue labels means to interchange red and blue on all
of them. The tests in an outside piece concern only the labels of
that piece. We enforce the row rule across all pieces.

\begin{lemma}[Moving two colours]\label{lem:route}
Fix a target piece and two colours, red and blue. In each other piece
partition the red and blue labels into opposite-colour pairs and
singletons. Suppose flipping the colours on any collection of whole
pairs and singletons preserves that piece's required tests.
In the target piece one can match every label of the smaller colour
into the larger colour, leaving the rest single, so that any selection
of whole matched pairs and singletons can be flipped. The changes can
be extended to the other pieces using only the two colours, preserving
the row rules and the specified outside tests.
\end{lemma}
\begin{proof}
Make a graph on the red and blue labels. Link the two labels in each
row containing both colours. Add a link for each prescribed pair
outside the target, keeping both links if the labels also share a
row. Each label has at most one link of each kind. The components are
paths, cycles (possibly of length two) and isolated vertices. Both
the colours of the vertices and the kinds of links alternate along
each path or cycle.

A target label has no pair link. It is therefore an endpoint or an
isolated vertex. A path joining two target labels begins and ends with
row links and so has odd length. Match its two endpoints, which have
opposite colours. Each remaining target label is alone among target
labels in its component. Pair as many of these labels as possible
across the two colours, leaving only labels of one colour single.
This covers the smaller class, or both classes if they have equal size.

For any selection in the target, flip the union of the components
meeting the selected labels. By construction this flips exactly the
selected labels in the target. A row containing both colours keeps
both, and a row containing only one can take the other. In each
outside piece the change is a union of whole pairs and singletons,
even if several components meet that piece. The hypothesis therefore
protects all the outside tests.
\end{proof}

The matching may depend on the current assignment. We must check the
effect in the target for whatever matching the lemma supplies. After
a change we can apply the lemma afresh.

\subsection{How to protect a piece}

\name{Balance and distinct points}
In an outside piece pair red and blue labels at equal points first.
Then match as many remaining labels as possible across the two
colours. Any selection of flips keeps both colours at points that
had both. A point with just one red or blue label still has just one.
Balance leaves at most one singleton, and flipping it interchanges
the two colour sizes. This protects the initial requirements, also
when a unit piece is treated as a single point.

\name{An independent triple and a pair}
Suppose the red labels form an independent triple $T$ and the blue
labels an independent pair $P$ in the matroid $N$ of the piece.
Choose $u\in T\sm\cl P$, possible since $T$ has rank three. In
\[
                         (N|(T\cup P))/\{u\}
\]
both $T\sm\{u\}$ and $P$ are independent pairs, since $T$ and
$P\cup\{u\}$ have rank three in $N$. In particular none of these four
labels is a loop. Match equal points in the contraction first and
then match the remaining labels. As above, any selection of matched
flips leaves two independent pairs in the contraction. Make $u$ a
singleton. Whichever colour receives $u$, its pair together with $u$
is independent in $N$ by the contraction formula. The other pair is
independent in $N$ as well. Thus the triple stays independent even
when it changes colour.

\name{The remaining cases}
Call a dependent triple \emph{bad}. With a bad triple and a pair,
balance and distinct points leave one triple and one independent
pair. The number of bad triples cannot increase. The same tests
keep two pairs independent. Whenever we need to control the number
of bad triples outside the target, we will choose the two colours
so that they do not both form triples in any such piece.

\subsection{Repairs with a pair available}

A bad triple $T$ has three distinct points on a line $H$. Suppose
another colour forms a pair $\{y,z\}$ with $y\notin H$. In the
matching of Lemma~\ref{lem:route}, let $x\in T$ be the partner of $y$.
If $z$ is not parallel to $x$, exchange $x$ and $y$. The new triple
has two distinct points on $H$ and one outside, and the new pair
$\{x,z\}$ is independent.

If $z$ is parallel to $x$, flip both matched pairs simultaneously
in this same matching. The new triple consists of $y,z$ and the
unmatched member of $T$. The last two occupy distinct points of $H$,
since the unmatched member is not parallel to $x$. The new pair
consists of two members of $T$. Both sets are independent.

\name{The smaller blocks in Theorem~\ref{th:block}\textup{(a)}}
For $k\ge3$ set aside the one block, if any, using the larger nullity
allowance. When $k=2$ the two allowances coincide, so treat all
blocks as small. By Lemma~\ref{lem:smaller}, each nonbasic piece in a
small block has just one triple. If it is bad, its line misses at
least $k+1$ labels, all in pairs. For $k=2$ this is impossible, as
there is only one pair. Otherwise apply the exchange above. Protect
the other small pieces as in the preceding subsection, requiring
only balance and distinct points in the block set aside. Each step
strictly decreases the total number of bad triples in the small
blocks, so we can solve them all.

\name{The remaining piece}
By Lemma~\ref{lem:larger} at most one nonbasic piece remains to be
solved. We can use any two colours there, since the outside tests
now protect every solved piece.

At rank five there is one quartet and every triple is independent.
A dependent quartet spans a flat of rank three, spanned also by
any three of its labels. Some triple contains a label outside this
flat, since the piece has rank five. Exchange that label with its
match in the quartet. The three retained labels together with the
incoming one are independent, and the new triple is independent too.

At ranks three and four suppose first that there are $p$ triples,
$1\le p<k$. Fix a bad triple $T$ on $H$. If a pair has a label
outside $H$, use the first exchange of this subsection. Otherwise
all pairs lie on $H$. The $k+1$ or more labels outside $H$ then
belong to the other $p-1$ triples. This rules out $p=1$, and since
$p-1<k+1$, some other triple $D$ contains at least two of these labels.
\begin{itemize}
\item If precisely two are outside, match $D$ to $T$. The partners
of the two outside labels lie at distinct points of $T$. At least one is
therefore not parallel to the third member of $D$. Exchange this
partner with its match. Each new triple has two distinct points on
$H$ and one outside.
\item If all three are outside, match $D$ to a pair on $H$, available
since $p<k$. Flip both matched pairs together. The new triple has
two distinct points on $H$ and one outside. The new pair consists of
two members of $D$ at distinct points outside $H$. This step leaves
$T$ unchanged and creates no bad triple. Use the new pair to repair
$T$, applying Lemma~\ref{lem:route} again to the new assignment.
\end{itemize}
Thus one or two applications strictly decrease the number of bad
triples. Repetition solves the piece.

\subsection{The case of \texorpdfstring{$k$}{k} triples}\label{sec:forced}

The only case left in Theorem~\ref{th:block}\textup{(a)} is a simple
piece of rank four with $3k$ labels, where $k\ge3$. Every colour is
a triple. We show that one or two matched exchanges suffice to reduce
the number of bad triples whenever it is positive. As in
Lin~\cite[Sects.~3--5]{Lin3}, we use the restrictions imposed by the
failure of all three exchanges in one matching.

Fix a bad triple $T$ on a line $H$. At least $k+1$ labels lie outside
$H$, distributed among $k-1$ other triples. Some triple $D$ contains
at least two of them. With exactly two, the exchange in the preceding
subsection makes both triples independent. Suppose then that all of
$D$ lies outside $H$.

Write $D=\{d_1,d_2,d_3\}$ and $T=\{x_1,x_2,x_3\}$ in the order of
one matching supplied by Lemma~\ref{lem:route}. Consider the three
possible exchanges $x_i,d_i$ separately, each from the current
assignment. Each repairs $T$. If one decreases the number of bad
triples, use it. Otherwise $D$ is independent and each replacement
$D_i=(D\sm\{d_i\})\cup\{x_i\}$ is bad. Indeed, if $D$ were bad to
begin with, even a bad replacement would give a strict decrease.
By simplicity the two retained labels of $D$ span a line, so
\begin{equation}\label{eq:forced}
         x_i\in H_i=\cl(D\sm\{d_i\}).
\end{equation}

By \eqref{eq:forced}, $T\subseteq\cl D$. Since $\cl D$ has rank
three and the piece has rank four, some third triple $E'$ contains
a label outside $\cl D$. Thus $r(D\cup E')=4>r(E')$, so we can
choose $d_j\in D\sm\cl E'$.

Now choose $i\ne j$ and exchange $x_i,d_i$. This leaves the number
of bad triples unchanged. The new bad triple $D_i$ spans $H_i$ and
still contains $d_j$. The triple $E'$ is untouched. Apply
Lemma~\ref{lem:route} afresh to $D_i$ and $E'$. At most one member
of $E'$ lies on $H_i$, since two would span $H_i$ and put $d_j$ in
$\cl E'$.

If exactly one lies there, the exchange for two labels outside a
line makes both triples independent. If none lies there, exchange
$d_j$ with its new match in $E'$. The incoming label lies outside
$H_i$, so it repairs $D_i$. In the other triple, $d_j$ lies outside
the span of the two retained labels, which are independent by
simplicity. Thus the second exchange strictly decreases the count.
Both exchanges preserve all solved pieces and the row rule. Repeating
this procedure proves case \textup{(a)}.

\subsection{Several pieces with two triples}

In case \textup{(b)} of Theorem~\ref{th:block},
Lemma~\ref{lem:smaller} leaves one or two triples in each nonbasic
piece, with all other colours forming pairs. Fix a bad red triple
on a line $H$ in the target. At least $k+1$ labels lie outside $H$.
A second triple, if present, accounts for at most three of them.
Thus at least $\lceil(k-2)/2\rceil$ colours form pairs with a label
outside $H$.

Forbid a partner colour if it and red both form triples in some
other piece. If $f$ distinct colours are forbidden, they require
at least $f$ distinct outside pieces, since a piece has at most
two triples. Counting just the red triples in these pieces and
the target gives at least $3(f+1)$ red labels. The row rule allows
at most one red label in each of at most $k+1$ rows. Consequently
\[
                 f\le\left\lfloor\frac{k-2}{3}\right\rfloor
                    <\left\lceil\frac{k-2}{2}\right\rceil
                    \qquad(k\ge3).
\]
An allowed pair is therefore available.

Repair the red triple with this pair. In every other nonbasic piece
the two colours form either two pairs or a triple and a pair. The
outside tests keep the number of bad triples there from increasing,
and the target loses one. Repeat the count in the current assignment
at each step. The total number of bad triples decreases to zero.

In both cases of Theorem~\ref{th:block}, we now have independence
in each block by reversing the reductions of Section~\ref{sec:null}.
For the terminal divisions into unit pieces use the size bounds
proved there, and for each flat split use the rank inequality for
restriction and contraction. The row rule holds throughout. A circuit
in a colour class would therefore be rainbow and would lie in one
block, a contradiction. This completes the proof of
Theorem~\ref{th:block}.

\begin{proof}[Proof of Theorem~\ref{th:null}]
Take a single block in Theorem~\ref{th:block}\textup{(a)}. An ordinary
partition into $k$ independent sets implies both bounds in
\eqref{eq:PL}. For sharpness the four-vertex example of
Section~\ref{sec:lift} has rank three and $3k$ labels, hence nullity
$3k-3$. It admits an ordinary partition into $k$ bases. Any partition
into $k$ independent sets must use three labels in each set. Each
rainbow basis uses an even number of the three differences, so a
rainbow partition is impossible.
\end{proof}

\section{The general bound and remaining questions}

\begin{proof}[Proof of Theorem~\ref{th:boundary}\textup{(iii)}]
Let $N=M/F$ have rank $d$ as in Theorem~\ref{th:exact}. If $d=0$,
then $\D=0$. Otherwise let $Y$ be the union of the $k$ projected
bases chosen in Section~\ref{sec:three}. We want to keep as many of
its $kd$ labels as the nullity threshold permits. Keep one basis and
add arbitrary further labels of $Y$ until the resulting set $Z$ has
size
\[
                       \min\{kd,d+3k-4\}.
\]
Since $Z$ still has rank $d$, its nullity is at most $3k-4$.
The restriction $N|Z$ is loopless, and its rows still have size
at most $k$. The $k$ chosen bases restricted to $Z$ cover it by
disjoint independent sets, giving the point and line bounds even
if some sets are empty. By Theorem~\ref{th:null}, $Z$ partitions
into $k$ independent rainbow sets. They form a packing in $N$,
so $b\ge|Z|$. Using Theorem~\ref{th:exact} and $d\le q$ gives
\[
       \D\le kd-|Z|=\max\{0,(d-3)(k-1)+1\}\le \outcome .
\]
\end{proof}

The only choice we made about $Z$ was to keep its rank and control
its size. Can the structure of the $k$ given bases force a larger
packing? For $q\ge4$, Corollary~\ref{cor:worst} expresses the extremal
problem in the range $4\le k\le n-q$ entirely in small rank. Given $k$
disjoint ordinary bases of rank at most $q$, how many labels must we
discard in the worst case to partition the rest into $k$ independent
rainbow sets? There are at most $n$ rows, each of size at most $k$,
and the rows may be dependent.

Two other questions concern the hypotheses of the repair argument.
Lemma~\ref{lem:local} uses two columns in addition to the deficient
column and the one supplying its replacement. How far do the deficit
bounds extend when only two or three columns are free? At the other
end of the range, for $k=n-1$ and independent free rows, our proof
uses girth to reduce the problem to rank at most three. Does the
ordinary partition condition still suffice at smaller girth?

\appendix
\section{Choosing an independent reserve}\label{app:reserve}

Suppose that after filling $k$ rainbow columns we must put all unused
labels into one independent set. We have $k+1$ disjoint independent
rows $P_i$ in a matroid $M$, with $p_i=|P_i|\ge k+1$ and $k\ge2$.
Write $P=\bigcup_iP_i$ and $q_i=p_i-k$. To leave exactly $k$ labels
in each row we must put $q_i$ of its labels aside. An \emph{independent
reserve} is an independent set $V\subseteq P$ meeting each row in
exactly $q_i$ labels.

To test the hypothesis below, start with $P$ and successively delete
any label that lies on no rainbow circuit of the current restriction.
Stop at any stage, possibly before the first deletion, and denote the
remaining set by $A$. In fact every rainbow circuit of $M|P$ survives.
At the first deletion of a member of such a circuit the whole circuit
would still be present. We must still place every label of $P$.

We use the two nullity bounds of Theorem~\ref{th:block}. For $k=2$
we also prove the conclusion with nullity at most $2k-1=3$ in every
block, although Theorem~\ref{th:block}\textup{(b)} itself requires
$k\ge3$.

\begin{samepage}
\begin{theorem}\label{th:reserve}
Suppose $A$ has a partition into blocks containing every rainbow circuit
of $M|A$ within individual blocks, with the nullity bounds in either
case of Theorem~\ref{th:block}. Then there is an independent reserve
$V$ for which $P\sm V$ partitions into $k$ independent rainbow columns
if and only if
\begin{equation}\label{eq:reserve}
             r\Big(\bigcup_{i\in I}P_i\Big)\ge \sum_{i\in I}q_i
                 \qquad(I\subseteq\{1,\ldots,k+1\}).
\end{equation}
\end{theorem}
\end{samepage}

\begin{proof}
Necessity follows by counting the members of $V$ in the indicated rows.
For sufficiency we first find an independent reserve and then modify it
so that the remaining labels satisfy the point and line bounds of
Theorem~\ref{th:block}.

\name{Finding a reserve}
Rado's independent representatives theorem~\cite{Rado} says that a
family of lists admits distinct representatives forming an independent
set if and only if the union of each subfamily has rank at least the
size of that subfamily. Take $q_i$ copies of the list $P_i$. Any
subfamily using the rows in $I$ has size at most $\sum_{i\in I}q_i$,
so \eqref{eq:reserve} gives precisely the required inequalities.

We recall the induction, keeping track of a choice we will use when
$k=2$. Call a subfamily \emph{tight} if the rank of its union equals
the number of lists in it. The empty family needs no representatives.
Otherwise take an inclusion-minimal nonempty tight subfamily
$\mathcal T$ if one exists, and the entire family if none exists.
Choose any list of $\mathcal T$ and any nonloop $x$ in that list as
its representative. The rank test on a single list ensures that a
nonloop exists. Remove the list and contract $x$, deleting it from
the other lists. Every nonempty subfamily left in $\mathcal T$ had
at least one unit of slack, and contraction costs at most one unit
of rank. Induction therefore completes the choice within $\mathcal T$.

If other lists remain, $\mathcal T$ was tight. Its representatives
$S$ span its union. For any $t$ remaining lists with union $X$, the
rank test on these lists together with $\mathcal T$ gives
\[
                r(S\cup X)-r(S)\ge |\mathcal T|+t-|S|=t.
\]
Thus after contracting $S$ and removing its labels from the lists
we can finish by induction. The contraction formula gives independence
of all the representatives together. In particular our first choice
of $x$ in $\mathcal T$ can always be honoured. Applying this argument
to the repeated row lists gives a reserve $V$.

\name{Disjoint requirements}
Work in the block restrictions on $A$ before removing $V$. Each of
the $k+1$ independent rows contributes at most one label to a point
and at most two to a line. Call a point of size $k+1$ \emph{heavy}
and a line of size greater than $2k$ \emph{overloaded}. We need the
reserve to meet each heavy point. A line of size $2k+1$ needs one
reserved label and a line of size $2k+2$ needs two. Call a reserved
label meeting such a requirement a \emph{hit}.

Nullity is supermodular, meaning that
\[
       \nu(X\cup Y)\ge \nu(X)+\nu(Y)-\nu(X\cap Y).
\]
This follows from the rank inequality for a union and intersection.
Two distinct overloaded lines in a block have nullity at least $2k-1$
each and meet in at most one point, of nullity at most $k$. Their
union would have nullity at least $3k-2$, exceeding either allowance
of Theorem~\ref{th:block}. A heavy point outside an overloaded line
in the same block is also impossible, since it adds at least $k$ to
the line's nullity.

Take each overloaded line as one group and each heavy point outside
such lines as a separate group. These groups are disjoint. Within a
line require one hit at each heavy point first, then any additional
hits needed on the line. Two heavy points already contain $2k+2$
labels, so the number of point requirements never exceeds the number
of hits requested on the line. A hit at a heavy point on a line counts
also towards the requirement for that line.

\name{Independence across groups}
Let $a$ count the separate points and $b,c$ the lines needing one
and two hits, respectively. Nullity is superadditive on disjoint
sets. Applying \eqref{eq:reserve} to all rows gives
\[
       ak+b(2k-1)+2ck\le\nu(P)\le k(k+1).
\]
Indeed the total quota is $|P|-k(k+1)$. The left side is
$k(a+b+2c)+(k-1)b$. Thus $a+b+2c\le k+1$ and $b\le k$, since
$b\ge k+1$ would already give more than $k(k+1)$.

A line needing one hit has two labels in every row except one, where
it has a single label. A line needing two hits has two in every row,
and a heavy point has one in every row. Since $b\le k$, some row
avoids all the exceptional rows. Its labels in each group form a
basis of that group, and their union is independent because they lie
in a single independent row. Hence the rank of the union of the groups
equals the sum of their ranks. Independent choices in the individual
groups are therefore jointly independent. To see this, extend each
choice to a basis of its group. Their union spans all groups and has
size equal to their joint rank.

\name{Protecting the requested hits}
Designate hits in $V$ as protected one at a time, in the order just
specified within each group. At a heavy point, protect a reserved
label there if one exists. For an additional hit on a line, protect
any unprotected member of $V$ on the line if possible. A second such
label is independent of the first since $V$ is independent.

Call the labels of the requested point or line \emph{eligible}.
Suppose the required hit is missing. For a point request take any
label $x$ at the point. Earlier requests in this group, if any,
were for a different heavy point. For a line request still outstanding
after the point requests, take the label $x$ in the exceptional row if
the line needs one hit. If it needs two, take a label $x$ independent
of the at most one hit already protected there. Such a label exists
since the line has rank two. In each case $x\notin V$, since an
eligible unprotected label in $V$ would already have been used.
Also $x$ is outside the span of the protected labels in its group
and hence, by rank additivity, outside the span of all protected labels.

In each row the eligible labels span $x$. At a point
the row contains a representative of that point. On a line two
eligible labels span the line by row independence, and the only
possible row with one eligible label contains $x$ itself.

If $x\in\cl V$, the unique minimal subset of $V$ spanning $x$ contains
an unprotected label $v$. Indeed this subset consists of the other
members of the circuit in $V\cup\{x\}$. Removing $v$ leaves $x$
unspanned. If $x\notin\cl V$, remove any unprotected $v$. One exists
since $|V|\ge k+1$ and fewer than $k+1$ hits are protected while a
request remains.

Now the row of $v$ contains an eligible label $y$ outside
$\cl(V\sm\{v\})$, since its eligible labels span $x$. We have
$y\ne v$, for $v$ was unprotected and the request was missing.
Replace $v$ by $y$ and protect $y$. This preserves independence and
the row quotas, and leaves every protected hit in place. In particular
a second hit cannot be parallel to the first. The number of protected
hits increases at each step until all requests are satisfied.

\name{Completing the placement}
Every point or line left in a block is contained in a flat of the
same rank in the original block, obtained by taking closure there.
The protected hits thus give \eqref{eq:PL}. Restriction cannot
increase nullity or create a circuit, and each row has at most $k$
labels left in $A\sm V$. The rows are independent, so there are no
loops. Whenever the remaining blocks satisfy either hypothesis of
Theorem~\ref{th:block}, apply it to $A\sm V$, omitting empty blocks.

In this case restore the deleted labels outside $V$, putting
each in any column that lacks its row. Such a column exists because
each row of $P\sm V$ has size $k$. A newly created circuit would be
rainbow and would contain a deleted label, which we ruled out at the
start of the appendix.

\name{The remaining case for two columns}
Let $k=2$ and suppose some block $B$ still has nullity three after
removing $V$. There are only six labels in $W=P\sm V$. The set
$B\sm V$ has rank at most three. Ranks one and two would require
four labels at a point or five on a line, contrary to \eqref{eq:PL}.
Thus $B\sm V=W$ has rank three. Every five members of $W$ have rank
three as well, since a line contains at most four.

Every rainbow circuit of $M|P$ lies in $W$. Indeed it lies in a
block of $A$, and all other blocks are contained in the independent
set $V$. Also $\nu(B)=\nu(W)=3$, so no label of $B\sm W$ lies in
a circuit of $B$. Deleting such a circuit member would decrease
nullity even though the remaining set still contains $W$.

Choose a new reserve $V'$ by the induction on lists. Each list in
$\mathcal T$ is a whole row and contains two labels of $W$. We can
choose one of them as the first representative. Now $W\sm V'$ has
at most five labels and nullity at most two, by the rank of every
five labels of $W$ and monotonicity of nullity. It inherits
\eqref{eq:PL} from $W$. If it is nonempty, apply
Theorem~\ref{th:block}\textup{(a)} to this single block. Fill
the remaining positions with the labels
of $V\sm V'$ in their own rows. They lie outside $W$ and hence on
no rainbow circuit, so both columns remain independent.
\end{proof}

\begin{example}
For $k\ge3$ take a direct sum, so independence is tested separately
in each summand. Use a simple line with $2k+1$ labels, $k-1$ separate
points with $k+1$ parallel copies each, and one coloop, a label in
every basis. Give each row one label from each of the $k-1$ points.
Give each of the first $k$ rows two labels of the line. Give the last
row the remaining label of the line and the coloop.

Every row is independent of size $k+1$, so each quota is one. Any
nonempty union of rows has rank at least $k+1$, which implies
\eqref{eq:reserve}. The coloop belongs to no circuit and may be
deleted for the test. The line and the $k-1$ points now form $k$
blocks, each meeting every row. Their nullities are $2k-1$ for the
line and $k$ for each point. Thus Theorem~\ref{th:block}\textup{(b)}
applies even though the total nullity is $k^2+k-1$.
\end{example}

\begingroup
\small
\let\oldbib\thebibliography
\renewcommand{\thebibliography}[1]{\oldbib{#1}\raggedright\setlength{\itemsep}{3pt plus 1pt}\setlength{\parskip}{0pt}}
\bibliographystyle{plain}
\bibliography{references}
\endgroup
\end{document}